\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,booktabs,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={The Clique Gap in Paley Graphs of Square Order},
 pdfsubject={Extremal combinatorics over finite fields},pdflang={en},pdfkeywords={Paley graph, maximal clique, interpolation, finite field},
 bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\DeclareMathOperator{\Span}{span}
\theoremstyle{definition}

\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}

\begin{document}
\pdfbookmark[0]{The Clique Gap in Paley Graphs of Square Order}{title}
\begin{center}
\vspace*{9pt}
{\fontsize{17.28}{22}\selectfont The Clique Gap in Paley Graphs of Square Order\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
For every odd prime power \(q\), we prove that a maximal clique in the
Paley graph of order \(q^2\) has size at most \((q+(q\bmod 4))/2\) or
exactly \(q\). This settles the 1996 size conjecture of Baker, Ebert, Hemmeter
and Woldar. Every clique above the threshold extends uniquely to a
clique of size \(q\). The proof compares two interpolation problems
related by Frobenius. For large primes, interpolation on pairs of
vertices gives a curve of low bidegree. For proper prime powers \(q\ge81\),
vanishing binomial coefficients allow us to separate the base-\(p\)
digits of the exponents and control the degrees of polynomial
relations. We formalize the {\hypersetup{linkcolor=black}\hyperlink{formal-index}{gap theorem and unique completion}} in Lean~4.
\end{abstract}

\section{How large can a maximal clique be?}\label{sec:intro}

In the Paley graph on \(15\,625=125^2\) vertices there is a clique
of size \(63\) to which no vertex can be added. Yet any \(64\) mutually
adjacent vertices determine a unique clique of size \(125\). We prove
that this jump occurs at an explicit threshold for every odd prime
power \(q>3\).

Write \(q=p^e\) with \(p\) an odd prime. The vertices of \(P(q^2)\)
are the elements of \(E=\F_{q^2}\). Two distinct vertices are adjacent
if their difference is a square in \(E\). Put
\[
 m_q=\frac{q+(q\bmod 4)}{2}=
 \begin{cases}
 (q+1)/2 &\text{if }q\equiv1\pmod4,\\
 (q+3)/2 &\text{if }q\equiv3\pmod4.
 \end{cases}
\]
A clique is \emph{maximal} if it is maximal under inclusion, and
\emph{maximum} if it has the largest possible size.

\begin{theorem}[Clique gap]\label{thm:gap}
For every odd prime power \(q\), a maximal clique in \(P(q^2)\) has
at most \(m_q\) vertices or exactly \(q\) vertices.
\end{theorem}

\begin{cor}[Unique completion]\label{cor:completion}
Every clique in \(P(q^2)\) with more than \(m_q\) vertices is contained
in exactly one clique of size \(q\).
\end{cor}

\subsection{The threshold and its history}

Regard \(E\) as an affine plane over \(\F_q\). A line whose direction
is a square is a clique, since \(\F_q^\times\) consists of squares in
\(E\). The maximum size is \(q\), as we recall below. Blokhuis proved
that these lines are the only cliques of size \(q\).\refn{1} Thus the
theorem identifies the exact size above which a clique must lie on a
line. The strict inequality matters.

Indeed, choose \(z\notin\F_q\) and keep the neighbors of \(z\) in
\(\F_q\). There are \((q-1)/2\) of them. The \(q+1\) directions
through \(z\) include \((q+1)/2\) square directions, of which just
one misses the line \(\F_q\). In 1996 Baker, Ebert, Hemmeter and Woldar\refn{2}
obtained a maximal clique by adjoining \(z\) when \(q\equiv1\pmod4\)
and both \(z,z^q\) when \(q\equiv3\pmod4\). For \(q>3\) these
examples have size \(m_q<q\). Their conjecture was that no larger
maximal clique falls short of \(q\). For \(q=3\) the interval is empty.

The construction has antecedents in finite geometry. Goryainov,
Masley and Shalaginov\refn{3} trace it to the proof of Theorem~5.2
of Hirschfeld and Sz\H onyi.\refn{4} They give a fractional linear
correspondence with a second construction\refn{5} and ask explicitly
in Problem~3 whether a maximal clique can have size strictly between
\(m_q\) and \(q\). Theorem~\ref{thm:gap} answers that question in
the negative. Their Problem~4, concerning the orbits at \(m_q\), is
a separate classification question.

For \(q\equiv3\pmod4\), in the basis \(1,\sqrt{-1}\) the norm on \(E\) is
\(x^2+y^2\), and a nonzero element is a square exactly when its norm is.
This gives the integral point set formulation of Kiermaier and Kurz.\refn{6}
In Yip's stability notation\refn{7} the result for \(q>3\), together
with Blokhuis's theorem, is \(\mathrm{ST}(q-m_q-1)\), best possible.
The stability results for higher power residues discussed there require
index at least three. Martin and Yip\refn{8} trace families of cliques of asymptotic size
\(q/2^j\) for fixed \(j\ge1\) to blocking set constructions of
Hirschfeld and Sz\H onyi\refn{4} and of Sz\H onyi.\refn{9}
For index two in Martin and Yip's Conjecture~6.4, the gap theorem
excludes every limit in \((1/2,1)\) for the ratio of maximal clique
size to \(q\) as \(q\to\infty\).

Brouwer reports a check of the gap for \(q<250\).\refn{10}
Chen, Goryainov and Hu\refn{11} study extra orbits for small \(q\).
The abstract of Hu and Chen\refn{12} states the expected description
for \(q\ge25\) as background and describes an analysis of six smaller
orders. Our information on that article is limited to its abstract
and bibliography. Brouwer, Goryainov, Shalaginov and Yip\refn{13}
present the size and orbit assertions as conjectural and report a
check through \(q=109\). We give a proof of the size assertion for
all \(q\), without assuming the orbit description. For a line \(L\) of
square direction and \(x\notin L\), Theorem~2.1 of Brouwer et al.\refn{13}
gives a unique maximal extension of the clique formed by \(x\) and
its neighbors on \(L\). Corollary~\ref{cor:completion} starts with
any clique above \(m_q\) and gives a maximum extension.

\subsection{Why the gap gives unique completion}

For a nonsquare \(u\in E\) and a clique \(S\), the map
\[
  S\times\F_q\longrightarrow E,\qquad (x,t)\longmapsto x+ut
\]
is injective. A collision of distinct pairs would make \(u\) a ratio of
nonzero squares. Thus \(|S|\le q\), with equality for \(\F_q\).

\begin{proof}[Proof of Corollary~\ref{cor:completion} from Theorem~\ref{thm:gap}]
Extend a clique \(T\), \(|T|>m_q\), to a maximal clique \(S\). The
theorem gives \(|S|=q\), so the map above is bijective for every
nonsquare \(u\). Suppose \(z\notin S\) is adjacent to all of \(T\).
Writing \(z=x+ut\) forces \(t\ne0\) and \(x\in S\setminus T\).
The set of ratios \((z-x)/t\) therefore contains all \((q^2-1)/2\)
nonsquares but has size at most \((q-|T|)(q-1)\), a contradiction.
Thus every clique containing \(T\) is contained in \(S\).
\end{proof}

\subsection{Two coordinates for one clique}

Put \(d=(q+1)/2\), and let \(K\) be an algebraic closure of \(E\).
The proof starts with a relation between two lists of field elements.

\begin{lemma}\label{lem:line}
A counterexample to Theorem~\ref{thm:gap} gives a noncollinear clique
of size \(m_q+1\). Its vertices satisfy
\[
 (z-t)^d=(z^q-t^q)^d .
\]
\end{lemma}
\begin{proof}
Every line containing two vertices of a clique is itself a clique,
by the square direction criterion. Thus a maximal clique of size
strictly between \(m_q\) and \(q\) contains a noncollinear triple.
Keep the triple and any further vertices needed to reach \(m_q+1\).
For \(z\ne t\), the ratio of the right side to the left is
\((z-t)^{(q^2-1)/2}=1\).
\end{proof}

For \(q\) prime, all coefficients of \((X-Y)^d\) survive in the field.
In Section~\ref{sec:spectral} we use them as eigenvalues of an
interpolation operator. When \(q\equiv1\pmod4\) we have only \(d+1\)
vertices, exactly enough for interpolation but one short of a direct
rigidity argument. Section~\ref{sec:large} compensates for the missing
point by interpolating on pairs. A pole calculation inspired by
Cochrane's work on Paley graphs of prime order\refn{14} gives a
low-degree curve through the points \((z,z^q)\). Comparing intersections
forces a fractional linear relation, from which collinearity follows.

For \(e\ge2\), most coefficients can vanish. After three small finite
checks in Section~\ref{sec:small}, we use this sparsity. First, a change
of coordinates gives an extra point at the expense of a sign at each
vertex. Sections~\ref{sec:marks} and~\ref{sec:contact} bound how
often the resulting points can lie on a given curve. Second, the
surviving coefficients give polynomial relations supported on specific
base-\(p\) digits (Section~\ref{sec:digits}). Shifting these digits
increases the number of relations without increasing their rank
proportionally. In Sections~\ref{sec:square}--\ref{sec:cubic} the
resulting degree bounds force too many points onto one curve.

We record the intersection estimate used throughout. By bidegree we mean
the two separate degrees. Write \(u_+=\max(u,0)\).

\begin{lemma}\label{lem:bezout}
Two coprime polynomials in \(K[X,Y]\) of bidegrees \((a,b)\) and
\((c,f)\) have at most \(af+bc\) common affine zeros. If the first
is irreducible, the sum of orders of vanishing of the second along
branches of the first at affine points is at most \(af+bc\).
\end{lemma}
\begin{proof}
For an irreducible first polynomial take the nonsingular projective
model of its curve. The coordinate functions \(X,Y\) have pole
divisors of degrees \(b,a\), respectively, by the degrees of the
corresponding function field extensions. A constant coordinate
contributes zero. Thus the second polynomial gives a nonzero function
with pole divisor of degree at most \(bc+af\). Its zero divisor has
the same degree, and every common affine zero contributes at least one
branch. Summing over irreducible factors proves the general estimate.
\end{proof}

\section{Interpolation and the signed binomial coefficients}\label{sec:spectral}

\begin{prop}\label{spectral:range}
Theorem~\ref{thm:gap} holds for \(q=9\) and for every odd prime \(q=p\)
with \(p\equiv3\pmod4\) or \(p<100000\).
\end{prop}

For prime \(q\), all the signed binomial coefficients
\[
  c_j=(-1)^j\binom dj\in\F_p,\qquad 0\le j\le d,
\]
are nonzero, since \(d<p\). This lets us compare the interpolation
weights in the two coordinates \(z\) and \(z^q\). With \(d+2\) points the
comparison already forces collinearity. With \(d+1\) points the \(c_j\)
appear as the eigenvalues of a common operator on the two lists of
values. An eigenvalue confined to low degrees gives a polynomial
relation in each of several coordinate systems.

\subsection{Preservation of interpolation weights}
Consider two lists \((x_i)_{i\in I}\) and \((y_i)_{i\in I}\) in \(E\), each
without repetitions, such that
\begin{equation}\label{spectral:powers}
  (x_i-x_j)^d=(y_i-y_j)^d\qquad (i,j\in I).
\end{equation}
In this and the next subsection assume that \(c_j\ne0\) for
\(0\le j\le d\), allowing composite \(q\) as well. For \(A\subseteq I\)
and \(i\in A\) put
\[
  \lambda_i(x,A)=\prod_{j\in A\setminus\{i\}}(x_i-x_j)^{-1},
\]
and define \(\lambda_i(y,A)\) in the same way.

\begin{lemma}\label{spectral:weights}
If \(|A|=d+1\), then \(\lambda_i(x,A)=\lambda_i(y,A)\) for every \(i\in A\).
\end{lemma}
\begin{proof}
Taking the coefficient of \(X^d\) in the Lagrange interpolation formula gives
\begin{equation}\label{spectral:lagrange}
  \sum_{i\in A}\lambda_i(x,A)P(x_i)=[X^d]P(X)
  \qquad(\deg P\le d).
\end{equation}
For each \(j\in A\) apply this to \(P(X)=(X-x_j)^d\) and use
\eqref{spectral:powers}. The polynomial
\[
  \sum_{i\in A}\lambda_i(x,A)(y_i-Y)^d
\]
takes the value \(1\) at all \(d+1\) nodes \(Y=y_j\), so it equals \(1\)
identically. The same holds with the \(y\)-weights. Comparing coefficients
of \(Y^j\) and cancelling \(c_j\) gives
\[
  \sum_{i\in A}\bigl(\lambda_i(x,A)-\lambda_i(y,A)\bigr)y_i^{d-j}
  =0\qquad(0\le j\le d).
\]
The Vandermonde matrix on the \(y_i\) is invertible, proving the claim.
\end{proof}

Suppose first that \(|I|\ge d+2\). Fix \(i\) and choose distinct \(j,k\)
different from \(i\). There is a \(d\)-element set \(B\) containing \(i\) and
avoiding \(j,k\). Applying Lemma~\ref{spectral:weights} on
\(B\cup\{t\}\) for \(t=j,k\) gives
\[
  \frac{y_i-y_t}{x_i-x_t}
    =\frac{\lambda_i(y,B)}{\lambda_i(x,B)}.
\]
Thus all slopes from \(i\) agree, and \(y_j=a x_j+b\) for all \(j\in I\),
with \(a^d=1\) by \eqref{spectral:powers}.

Now let \(|I|=d+1\), and write \(\lambda_i\) for the common weights on \(I\).
On polynomials of degree at most \(d\) define
\[
  M_xP(X)=\sum_{i\in I}\lambda_i P(x_i)(x_i-X)^d,
\]
with \(M_y\) defined analogously. In the two evaluation bases these
operators have the same matrix, by \eqref{spectral:powers}. In particular,
if \(P(x_i)=Q(y_i)\) at every node, then
\begin{equation}\label{spectral:transfer}
  (M_xP)(x_i)=(M_yQ)(y_i)\qquad(i\in I).
\end{equation}
Both operators preserve the degree filtration. Indeed, for
\(\deg P\le j\le d\), formula~\eqref{spectral:lagrange} gives
\begin{equation}\label{spectral:top}
  [X^j]M_xP
   =c_j\sum_{i\in I}\lambda_i P(x_i)x_i^{d-j}
   =c_j[X^d]\bigl(P(X)X^{d-j}\bigr)=c_j[X^j]P.
\end{equation}
Thus the diagonal entries in the monomial basis are exactly the \(c_j\).

\begin{lemma}\label{spectral:degree}
Suppose \(|I|=d+1\) and no affine function sends \(x_i\) to \(y_i\) for all \(i\).
The interpolant \(F\in E[X]\) of degree at most \(d\) with \(F(x_i)=y_i\)
has degree \(k\) satisfying
\[
   2\le k<d,\qquad c_{jk}=c_j\quad(1\le j,\ jk\le d).
\]
If \(y_i=x_i^q\) for every \(i\), then \(k^2\ge d+1\).
\end{lemma}
\begin{proof}
We have \(k\ge2\), hence \(d>1\). By \eqref{spectral:lagrange},
\([X^d]F=\sum_i\lambda_i y_i=0\), using the \(y\)-nodes for the last
equality. For \(jk\le d\), apply \eqref{spectral:transfer} to \(F^j\)
and \(Y^j\). It gives the polynomial identity
\[
  M_x(F^j)=\bigl(M_y(Y^j)\bigr)\circ F,
\]
since both sides have degree at most \(jk\) and agree at all \(d+1\)
abscissas. Comparing the coefficients of degree \(jk\) gives
\(c_{jk}\operatorname{lc}(F)^j=c_j\operatorname{lc}(F)^j\), as required.

In the last assertion let \(\overline F\) be obtained by raising the
coefficients to the \(q\)th power. Then
\(\overline F(F(x_i))=F(x_i)^q=x_i\).
The nonzero polynomial \(\overline F\circ F-X\) has degree \(k^2\)
and at least \(d+1\) roots.
\end{proof}

\subsection{Low-degree relations in reciprocal coordinates}
\begin{lemma}\label{spectral:window}
Suppose \(|I|=d+1\) and there are integers \(h,r\) with
\begin{equation}\label{spectral:test}
  1\le h\le r\le d,\qquad r<p,\qquad 2r^2<d+1,\qquad
  c_j\ne c_h\quad(r<j\le d).
\end{equation}
Then there are \(a,b\in E\) with \(a^d=1\) and \(y_i=a x_i+b\) for all \(i\).
\end{lemma}
\begin{proof}
Write \(c=c_h\) and let \(\ell\) be the least positive index with \(c_\ell=c\).
We construct a monic polynomial \(P\) of degree \(\ell\) for which \(M_xP-cP\)
is constant. Start with \(P=X^\ell\). The top term cancels by
\eqref{spectral:top}. In descending degrees \(j=\ell-1,\ldots,1\), adding
\(aX^j\) to \(P\) changes the coefficient of degree \(j\) in \(M_xP-cP\)
by \(a(c_j-c)\) without changing higher coefficients. Since \(c_j\ne c\),
we can cancel each such coefficient.
This argument also works when \(c=c_0\).

Interpolate \(Q\) of degree at most \(d\) with \(Q(y_i)=P(x_i)\). The values
are not all equal, as \(P\) is nonconstant of degree less than \(|I|\).
By \eqref{spectral:transfer}, \(M_yQ-cQ\) takes the same constant value
at all nodes and hence is constant. Comparing leading terms gives
\(c_{\deg Q}=c\), so \(\deg Q\le r\). We have obtained a relation
\[
  P(x_i)=Q(y_i)\qquad(i\in I),\qquad 1\le\deg P,\deg Q\le r.
\]

For each \(t\in I\) replace the pair at \(t\) by \((0,0)\) and the other
pairs by
\[
  \left(\frac{1}{x_i-x_t},\frac{1}{y_i-y_t}\right)\qquad(i\ne t).
\]
Each new list is injective and \eqref{spectral:powers} still holds.
For two indices away from \(t\) this follows by writing the first
difference as \((x_j-x_i)/((x_i-x_t)(x_j-x_t))\) and likewise for \(y\).
Differences with the zero pair follow by inversion. We obtain new
polynomials \(P_t,Q_t\) of positive degrees \(a_t,b_t\le r\). Clearing
denominators gives the polynomial
\[
  B_t(X,Y)=(X-x_t)^{a_t}(Y-y_t)^{b_t}
  \left(P_t\!\left(\frac1{X-x_t}\right)
       -Q_t\!\left(\frac1{Y-y_t}\right)\right).
\]
It has bidegree at most \((a_t,b_t)\) and vanishes at all original
pairs, including the pair at \(t\), since
\begin{equation}\label{spectral:fibre}
  B_t(x_t,Y)=\operatorname{lc}(P_t)(Y-y_t)^{b_t}.
\end{equation}
In particular \(B_t\) is nonzero.

Factor \(P(X)-Q(Y)\) over \(K\). The sum of the two degrees over its
distinct irreducible factors is at most \(2r\). Since \(|I|>2r^2\), some
factor \(D\) of bidegree \((u,v)\) contains more than \(r(u+v)\) of the pairs.
For every \(t\), Lemma~\ref{lem:bezout} forces \(D\mid B_t\), since otherwise
the number of common pairs is at most \(u b_t+v a_t\le r(u+v)\).

The leading coefficient of \(D\) in \(Y\) divides the nonzero constant
leading coefficient of \(P(X)-Q(Y)\) in \(Y\). Thus \(v>0\), since a factor
of \(Y\)-degree zero would be constant, and we can scale \(D\) to be monic
in \(Y\). By \eqref{spectral:fibre}, for \emph{every} \(t\in I\) we have
\(D(x_t,Y)=(Y-y_t)^v\). The coefficient of \(Y^{v-1}\) therefore recovers
the entire second list. Namely,
\[
  U(X)=-\frac1v[Y^{v-1}]D(X,Y),\qquad
  U(x_t)=y_t,\qquad \deg U\le u\le r,
\]
where \(1\le v\le r<p\) allows division. Interchanging coordinates yields
\(V\) of degree at most \(r\) with \(V(y_t)=x_t\). Then \(V\circ U-X\)
has degree at most \(r^2\) and vanishes at all \(d+1\) distinct \(x_t\).
Hence \(V\circ U=X\), forcing \(\deg U=1\). Two pairs determine its
coefficients in \(E\), and \eqref{spectral:powers} gives the claim.
\end{proof}

\subsection{A finite certificate for the binomial row}
\begin{lemma}\label{spectral:finite}
For every prime \(p=4k+1<100000\), condition~\eqref{spectral:test} holds
with \(d=2k+1\).
\end{lemma}
\begin{proof}
Here \(d\) is odd and \(2d\equiv1\pmod p\). The binomial recurrence and
reflection give
\begin{equation}\label{spectral:row}
  c_0=1,\qquad
  c_j=c_{j-1}\frac{j-1-d}{j}\quad(1\le j\le d),\qquad
  c_{d-j}=-c_j.
\end{equation}
Thus one need only compute \(c_0,\ldots,c_k\). For a proposed \(r\le k\),
an index \(1\le h\le r\) works for the last condition in
\eqref{spectral:test} exactly when
\begin{equation}\label{spectral:choose}
   c_h\notin\{c_{r+1},\ldots,c_k\},\qquad
   -c_h\notin\{c_0,\ldots,c_k\}.
\end{equation}

The table gives a common \(r\) for each interval \(L\le k<H\).
The column \(\nu\) counts the indices \(k\) for which \(4k+1\) is prime.
In every row \(r^2\le L\), so \(r\le k<p\) and \(2r^2<2k+2=d+1\).
\begin{center}
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}
\toprule
\(L\) & \(H\) & \(r\) & \(\nu\) & \(L\) & \(H\) & \(r\) & \(\nu\)\\
\midrule
1&2&1&1      &110&208&10&29\\
2&3&1&0      &208&403&13&51\\
3&5&1&2      &403&793&6&100\\
5&10&1&2     &793&1574&6&179\\
10&19&2&4    &1574&3136&13&340\\
19&25&1&2    &3136&6259&8&634\\
25&37&2&4    &6259&12506&9&1176\\
37&61&3&9    &12506&25000&9&2233\\
61&110&3&17  &\multicolumn{3}{r}{Total}&4783\\
\bottomrule
\end{tabular}
\end{center}
One can verify the table directly by trial division of each \(4k+1\)
up to its square root, followed for each prime by
\eqref{spectral:row} and a search through \(h=1,\ldots,r\) in
\eqref{spectral:choose}. All \(4783\) primes admit such an \(h\).
We give a second way to check the computation using only three integer
tests per interval. These tests certify coverage of the primes as well
as the absence of later occurrences.

For the interval \([L,H)\) put \(s=\lfloor(4H+2)/6\rfloor\).
Generate integers \(M,T\) by starting with \(M=1,T=0\). For each prime
\(p=4k+1\) with \(L\le k<H\), take the first \(h\) passing
\eqref{spectral:choose}, and update
\[
  T\ \longleftarrow\ T+M\bigl((2c_h-T)M^{-1}\bmod p\bigr),
  \qquad M\ \longleftarrow\ Mp
\]
in this order, taking the least nonnegative residue. This encodes the
chosen \(2c_h\) simultaneously. The following verification is independent
of how the integers were found.

Set \(u_0=v_0=1\) and
\[
  u_{i+1}=(2i+1)u_i,\qquad v_{i+1}=(2i+4)v_i.
\]
Form the products
\[
\begin{aligned}
  A&=\prod_{0\le i<r}(u_i+Tv_i),\\
  B&=(T+2)\prod_{0\le i<r}(u_i-Tv_i)
       \prod_{r\le i<H-1}(u_i^2-T^2v_i^2).
\end{aligned}
\]
In all \(17\) intervals \(s\le2L\), and the three checks give
\begin{equation}\label{spectral:certificate}
  \prod_{L\le k<H}(4k+1)\ \Bigm|\ M u_s^2,\qquad
  A\equiv0\pmod M,\qquad \gcd(M,B)=1.
\end{equation}
Check the first divisibility over the integers. In \(A,B\) one can
reduce after each multiplication modulo \(M\),
starting with \(u_0=1\) and \(Tv_0=T\) and updating both by the displayed
recurrences. The final products in \(B\) use \(\sum(H-1-r)=50045\)
factors in total. Empty products are \(1\).

To see sufficiency, let \(p=4k+1\) be any prime with \(L\le k<H\).
All factors of \(u_s\) are at most \(2s-1<4L+1\le p\), so the first
check forces \(p\mid M\). For \(0\le i<k\), \eqref{spectral:row} gives
\[
  u_i+2c_{i+1}v_i=0\quad\text{in }\F_p,\qquad v_i\ne0.
\]
Indeed \(2c_1=-1\) and \(c_{i+2}/c_{i+1}=(2i+1)/(2i+4)\) for
\(i+1<k\), and the factors of \(v_i\) are at most \(2k<p\).
The vanishing of \(A\) modulo \(p\) therefore gives
\(T=2c_h\) in \(\F_p\) for some \(1\le h\le r\). Since \(p\nmid B\),
its factor \(T+2\) rules out \(c_0=-c_h\), and the first product rules
out \(c_j=-c_h\) for \(1\le j\le r\). Its last product excludes both
signs for \(r<j\le k\), by taking \(i=j-1\). This proves
\eqref{spectral:choose} and the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{spectral:range}]
By Lemma~\ref{lem:line}, a counterexample would give a noncollinear
clique of size \(m_q+1\) and hence lists \(x_i=z_i\), \(y_i=z_i^q\)
satisfying \eqref{spectral:powers}. An affine relation between these
lists would place all the \(z_i\) on an \(\F_q\)-line. Indeed, for two
distinct nodes \(u,v\) every ratio \((z_i-u)/(v-u)\) would be fixed by
the \(q\)th power map.

For \(q=p\equiv3\pmod4\) there are \(d+2\) nodes, so the slope argument
after Lemma~\ref{spectral:weights} applies. For \(q=p\equiv1\pmod4\)
with \(p<100000\) there are \(d+1\) nodes, and
Lemmas~\ref{spectral:finite} and~\ref{spectral:window} give the same
contradiction.

Finally, for \(q=9\) we have \(d=5\) and six nodes. In characteristic
three the signed row is \((1,1,1,-1,-1,-1)\), so every entry is nonzero.
Lemma~\ref{spectral:degree} gives \(2\le k<5\), \(k^2\ge6\) and
\(c_k=c_1\). The first two conditions leave \(k=3,4\), both excluded by
the last.
\end{proof}

\section{Hermite interpolation for large primes}\label{sec:large}

\begin{prop}\label{large:prime}
If \(p\ge 100000\) is prime and \(p\equiv1\pmod4\), every clique of
size at least \((p+3)/2\) in the Paley graph on \(\F_{p^2}\) lies on
an affine \(\F_p\)-line.
\end{prop}

It suffices to treat a clique \(S\) of size exactly \(n=(p+3)/2\),
since one can retain any noncollinear triple when taking a subset.
Write
\[
  q=p,\qquad h=(p-1)/2,\qquad d=h+1=n-1,\qquad y_z=z^p .
\]
We call \((z,y_z)\), for \(z\in S\), the marks. The two identities
we need are
\begin{equation}\label{large:identities}
  (z-w)^d=(y_z-y_w)^d,\qquad
  \bigl((z-w)(y_z-y_w)\bigr)^h=1\quad(z\ne w).
\end{equation}
Both follow from the square condition since
\(d(p-1)=h(p+1)=(p^2-1)/2\). The first holds also on the diagonal.

The first identity lets us interpolate on ordered pairs of vertices.
We obtain a curve of small bidegree through all the marks. Using the
second identity, we then compare irreducible components of that curve
and find one of bidegree \((1,1)\) containing a strict majority.
The final step extends agreement on this majority to the whole clique.

\subsection{A polynomial relation on ordered pairs}

For \(z,w\in S\) put \(P_{zw}(X)=(X-z)(X-w)\). Write
\(\partial^{[r]}P(X)\) for the coefficient of \(B^r\) in \(P(X+B)\).
We work over \(K\), with polynomials indexed by the full grid \(S^2\).

\begin{lemma}\label{large:relation}
There are polynomials \(c_{rab}\in K[X]\) of degree less than \(p\),
not all zero, such that for every \((z,w)\in S^2\),
\begin{equation}\label{large:syzygy}
  \sum_{\substack{0\le r<n\\0\le a,b<25}}
    c_{rab}(X)y_z^a y_w^b\,\partial^{[r]}(P_{zw}^n)(X)=0 .
\end{equation}
\end{lemma}

\begin{proof}
Consider the space in \(K^{S^2}\) spanned by the coefficient vectors
in \(X\) of \(y_z^a y_w^b P_{zw}^n\) for \(0\le a,b<25\).
The choice \(n=d+1\) makes both the values and the first derivatives
accessible from \eqref{large:identities}. Indeed, a polynomial of degree
at most \(2n\) is determined linearly by its coefficient of \(X^{2n}\)
and its values and first derivatives at the \(n\) nodes in \(S\).
With these data zero, it has degree below \(2n\) and is divisible by
\(\prod_{t\in S}(X-t)^2\). For \(P_{zw}^n\) the top coefficient is \(1\).
At \(t\in S\) the other two data are
\[
  \bigl(t^2-t(z+w)+zw\bigr)P_{zw}(t)^d,\qquad
  n(2t-z-w)P_{zw}(t)^d .
\]

We adapt Cochrane's reduction of mixed monomials
in Section~3.2, equations (3.4)--(3.5), of his paper.\refn{14}
The exponent here is \(d\), and we must keep track of the index
\(p\) separately. Introduce polynomials \(C_i\) by
\[
  ((T-Y)(T-Z))^d=\sum_{i=0}^{2d} C_i(Y,Z)T^i,\qquad C_{-1}=0 .
\]
Substitution of \(y_t,y_z,y_w\) for \(T,Y,Z\) gives \(P_{zw}(t)^d\).
Also \(C_{2d}=1\). Hence the required space is contained in the sum
of three copies of the span of
\[
  y_z^a y_w^b C_i(y_z,y_w)
  \qquad (0\le i\le 2d,\ 0\le a,b<25),
\]
multiplied pointwise by \(1,z+w,zw\), respectively.
Differentiating in \(T\), multiplying by \((T-Y)(T-Z)\) and comparing
coefficients of \(T^{i-1}\) gives
\[
  iYZ C_i=(i-1-d)(Y+Z)C_{i-1}+(2d-i+2)C_{i-2}
  \qquad (1\le i\le 2d).
\]
For \(a,b\ge1\) and \(i\) nonzero in \(K\), multiply this identity by
\(Y^{a-1}Z^{b-1}/i\). This reduces the index \(i\) while keeping both
exponents below \(25\). There are \(49\) pairs with \(a=0\) or \(b=0\).
Since \(2d=p+1\), the remaining \(24^2\) pairs are needed only at
\(i=0,p\). Thus the dimension is at most
\[
  3\bigl(49(2d+1)+2\cdot24^2\bigr)=294n+3309 .
\]

The coefficient vectors of every Hasse derivative lie in the same
space, as do those of the sum in \eqref{large:syzygy}. This sum has
degree less than \(p+2n\). Setting it equal to zero imposes at most
\((p+2n)(294n+3309)\) scalar linear conditions. There are \(625np\)
unknowns. Since \(n>50000\) and \(p+2n=2p+3\), the number of conditions
is below \(2.01p\cdot295n<625np\).
\end{proof}

\subsection{Expansion at a marked pole}

The argument at the pole draws on Sections~3--4 of Cochrane's paper\refn{14}.
The coefficient bound in Lemma~\ref{large:relation} will let us finish
the expansion by substituting \(Y=X^p\).

\begin{lemma}\label{large:curve}
A nonzero polynomial in \(K[X,Y]\) of bidegree at most \((100,24)\)
vanishes at every mark.
\end{lemma}

\begin{proof}
We claim that for some \(z\in S\) the columns
\begin{equation}\label{large:poles}
  \bigl((z-w)^{-j} y_w^b\bigr)_{w\in S\setminus\{z\}},
  \qquad 0\le j<100,\quad 0\le b<25,
\end{equation}
are dependent. Indeed, given a nontrivial dependence with coefficients
\(\lambda_{jb}\), the polynomial
\[
  \sum_{j,b}\lambda_{jb}(z-X)^{100-j}Y^b
\]
is nonzero by a change of variable. It vanishes at the other marks
by clearing denominators and at \((z,y_z)\) because \(100-j\ge1\).

Suppose then that the columns are independent for every \(z\).
In \eqref{large:syzygy} let \(m\) be the largest \(r\) with some
\(c_{rab}\ne0\), and write
\[
  A_{rb}(X,Y)=\sum_{a=0}^{24}c_{rab}(X)Y^a .
\]
Fix \(z\), put \(U=X-z\) and, for \(w\ne z\), put \(V=X-w\).
For \(0\le j\le m\) set
\[
  G_{jb}=\sum_{r=0}^{m}\binom n{r-j} U^{m-r} A_{rb}(X,y_z),
\]
where a negative lower index gives zero. Taking the term of order \(j\)
from \((V+B)^n\) and of order \(r-j\) from \((U+B)^n\) gives the term
\(\binom n{r-j}\binom nj U^{n-r+j}V^{n-j}\) in the Hasse derivative.
Thus, after division by \(U^{n-m}V^n\) in \(K(X)\), \eqref{large:syzygy} reads
\[
  \sum_{j=0}^{m}\sum_{b=0}^{24}
      \binom nj U^j G_{jb}\,V^{-j}y_w^b=0 .
\]
The resulting expression has only powers of \(V\) in the denominators.
We can therefore work in \(K[U]/(U^{100})\), where \(V=U+z-w\) is a unit.
Only \(j<100\) contribute. The columns \((V^{-j}y_w^b)_w\) for these
indices have a square minor of full column size with unit determinant,
by reduction modulo \(U\) and \eqref{large:poles}. Consequently every
coefficient \(\binom nj U^j G_{jb}\) for \(j\le m,\ j<100\) is zero in
this ring. Since \(m<n<p\), all these binomial coefficients are units.
In particular \(U^{50}\mid G_{jb}\) for \(0\le j\le k=\min(m,49)\).

We show that these \(k+1\) conditions isolate the term with \(r=m\).
Fix \(b\), work modulo \(U^{50}\), and put
\(D_r=U^{m-r}A_{rb}(X,y_z)\). Terms with \(r<m-k\) vanish, so
\[
  \sum_{r=m-k}^{m} \binom n{r-j} D_r=0
  \qquad (0\le j\le k).
\]
For a system of this form with upper binomial index \(u\) and
first column indexed by \(\lambda\), combine consecutive rows using
\begin{align*}
  (r-\lambda)\binom{u+1}{r-j}
    &=(u+1)\binom u{r-j-1}\\
    &\quad +(j-\lambda)
        \left(\binom u{r-j}+\binom u{r-j-1}\right).
\end{align*}
This follows from Pascal's identity and holds also for \(r\le j\).
It removes the column \(\lambda\), replaces \(D_r\) by
\((r-\lambda)D_r\), and raises \(u\) by one at the cost of one row.
After \(k\) steps we obtain
\[
  k!\binom{n+k}{m}D_m=0 .
\]
This includes \(k=0\). The scalar is nonzero because \(n+49<p\).
We have proved
\[
  (X-z)^{50}\mid A_{mb}(X,y_z)\qquad(z\in S,\ 0\le b<25).
\]

Choose \(b\) with \(A_{mb}\ne0\). In \(A_{mb}(X,X^p)\) the exponents
from the \(a\)-th summand lie in \([pa,pa+p-1]\), so this polynomial
is nonzero and has degree less than \(25p\). Its difference from
\(A_{mb}(X,y_z)\) is divisible by \(X^p-y_z=(X-z)^p\). Its \(n\)
distinct roots therefore contribute multiplicity at least
\(50n=25p+75\), a contradiction.
\end{proof}

\subsection{A square identity on two curves}

To compare components we will let a point move on one curve and
evaluate polynomials at fixed points on another. We first give the
algebraic part of the comparison. In this subsection \(q=p^e\) may be
any odd prime power. Put \(h=(q-1)/2\). The formulation with signs will also
apply to the composite parameters.

Let \(F(X,Y)\) and \(D(U,V)\) be irreducible over \(K\), of bidegrees
\((f,f)\) and \((g,g)\) with \(f,g>0\). Let \(r,s\) be the images of
\(X,Y\) in
\[
  L=\operatorname{Frac}\bigl(K[X,Y]/(F)\bigr).
\]
Thus a polynomial over \(K\) vanishes at \((r,s)\) precisely when it
is divisible by \(F\). In particular \(r\) is transcendental over \(K\)
since \(F\) has positive \(Y\)-degree.
The polynomial \(D\) remains irreducible over any field extension of
\(K\). Indeed, given a factorization there, specialize the finitely
generated \(K\)-algebra of the factor coefficients to \(K\) by the weak
Nullstellensatz. The total degrees of the two factors cannot drop, as
their sum is the fixed degree of \(D\). A factorization into nonconstant
polynomials would therefore persist over \(K\).

\begin{lemma}\label{large:square}
Let \(J\) be a set of more than \(2g(a+b+1)\) distinct points
\((u,v)\) of \(D\) with \(u^q=v\) and \(v^q=u\). Suppose \(A,B\) in
\(L[U,V]\) have bidegree at most \((a,b)\), and \(A\) does not vanish
on all of \(J\). If at each such point
\[
  B(u,v)=\epsilon_{u,v}\bigl((r-u)(s-v)\bigr)^h A(u,v),
  \qquad \epsilon_{u,v}^2=1 ,
\]
then \(D\nmid A\) and
\begin{equation}\label{large:congruence}
  (r-U)(s-V)B^2\equiv (r^q-V)(s^q-U)A^2\pmod D .
\end{equation}
\end{lemma}

\begin{proof}
The nonzero evaluation gives \(D\nmid A\). Square the equality and
multiply by \((r-u)(s-v)\). Since \(2h+1=q\), the resulting equality
is \eqref{large:congruence} at the point \((u,v)\). The difference of
the two sides has bidegree at most \((2a+1,2b+1)\). If \(D\) did not
divide it, Lemma~\ref{lem:bezout} over an algebraic closure of \(L\)
would bound the number of points by \(2g(a+b+1)\). Divisibility by
\(D\) descends to \(L\), for instance by polynomial division.
\end{proof}

\begin{lemma}\label{large:class}
Suppose \(f,g<q\) and \(g<p\). If \eqref{large:congruence} holds
for \(A,B\in L[U,V]\) with \(D\nmid A\), then \(F,D\) agree up to a
nonzero scalar after identifying their variables, and \(f=g=1\).
\end{lemma}

\begin{proof}
We examine the fiber \(U=r\). The polynomial \(D(r,V)\) has degree
\(g\) and is squarefree over \(L\). Indeed \(D\) is irreducible over
\(K(U)\) by Gauss's lemma and separable in \(V\) since \(0<g<p\).
The embedding \(K(U)\to L\) sending \(U\) to \(r\) preserves
coprimality with its derivative. Moreover,
\[
  D(r,r^q)\ne0,\qquad s^q-r\ne0 .
\]
For the first assertion the exponents in \(D(U,U^q)\) from different
powers of \(V\) are disjoint because \(\deg_U D<q\). Failure of the
second would give \(F\mid X-Y^q\), impossible since \(X-Y^q\) is
irreducible and \(f<q\).

In the domain \(R=L[U,V]/(D)\), write
\[
  T=r-U,\qquad W=s-V,\qquad J_0=(r^q-V)(s^q-U).
\]
Since \(\deg_V D>0\), we have \(T\ne0\). The quotient
\[
  R/(T)\simeq L[V]/(D(r,V))
\]
is reduced by squarefreeness, and the two nonvanishing conditions
make \(J_0\) a unit there. Reducing \(TW B^2=J_0 A^2\) modulo \(T\)
gives \(A=T A_1\) in \(R\). Cancelling \(T\) now gives
\(W B^2=T J_0 A_1^2\). Thus \((WB)^2=0\) modulo \(T\), whence
\(WB=T B_1\). Substitution gives
\[
  TW B_1^2=J_0(W A_1)^2 .
\]
The same identity recurs with \(A\) replaced by \(W A_1\), and
\(WA=T(W A_1)\). Iteration yields \(T^i\mid W^i A\) in \(R\) for
every \(i\ge1\).

It remains to account for any zeros of \(A\) on the fiber.
The resultant \(\operatorname{Res}_V(D,A)\) is a nonzero polynomial
in \(L[U]\) by irreducibility and \(D\nmid A\). It belongs to
\((D,A)\), so in \(R\) it is a multiple of \(A\). Write it as
\(T^\nu C(U)\) with \(C(r)\ne0\). Taking \(i=\nu+1\) above and
cancelling \(T^\nu\) gives \(T\mid W^{\nu+1}C(U)\) in \(R\).
Reducedness modulo \(T\) now gives \(D(r,V)\mid s-V\). Its positive
degree forces \(g=1\) and \(D(r,s)=0\). Thus \(F\mid D\), which proves
the lemma.
\end{proof}

\subsection{Comparing two components}

Return to \(q=p\), \(h=(p-1)/2\) and the marks of \(S\). We use
the norm identity in \eqref{large:identities} to produce the hypothesis
of Lemma~\ref{large:square}. The two components may coincide, and the
two sets of marks may overlap.

\begin{lemma}\label{large:comparison}
Let \(F,D\) be as above with \(1\le f,g<p\). Suppose \(I\) is a set
of marks on \(F\) and \(J\) a set of marks on \(D\). For integers
\(j\ge1\) and \(k\ge j+g\), put \(\ell_t=g(2t+2-g)\) for \(t\ge g\).
If
\begin{equation}\label{large:tests}
  |J|>2g(2k+1),\qquad
  (|I|-2f^2)j\ell_{k-j}>2fh\ell_k ,
\end{equation}
then \(F,D\) agree up to a scalar and \(f=g=1\).
\end{lemma}

\begin{proof}
For \(g\le t\le k\), let \(W_t\subset K^J\) consist of the evaluations
on \(J\) of polynomials of bidegree at most \((t,t)\). Since
\(|J|>2gt\), the kernel of evaluation consists exactly of the multiples
of \(D\), by Lemma~\ref{lem:bezout}. The multiplier has bidegree at
most \((t-g,t-g)\). In particular
\[
  \dim W_t=(t+1)^2-(t+1-g)^2=\ell_t .
\]
View \(H=(X-U)(Y-V)\) as a vector of polynomials in \(X,Y\) by
evaluating \(U,V\) on \(J\). Let \(\pi\) denote the quotient map
\(K^J\to K^J/W_k\). We study the polynomial matrix of
\[
  W_k\longrightarrow K^J/W_k,\qquad A\longmapsto \pi(H^h A),
\]
where the spaces are extended to \(K[X,Y]\) and multiplication is
pointwise. We claim that at \((r,s)\), the generic point of \(F\),
this matrix has a nonzero kernel over \(L\).

Otherwise some minor \(\Delta(X,Y)\) using all \(\ell_k\) columns is
nonzero at \((r,s)\). Thus \(F\nmid\Delta\), and both degrees of
\(\Delta\) are at most \(h\ell_k\). Fix a center \((x,y)\in I\) and
write \(H_0=(x-U)(y-V)\). The subspace \(H_0^j W_{k-j}\) of \(W_k\)
has dimension \(\ell_{k-j}\). Indeed, if \(H_0^j A\) evaluates to
zero on \(J\), then \(D\mid H_0^j A\) by the degree bound, so \(D\mid A\)
as \(D\) divides neither linear factor of \(H_0\).

Choose a basis of \(W_k\) extending a basis of this subspace. The
minor changes only by a nonzero constant. In the column indexed by
\(H_0^j A\), expand \(H^h\) about \(H_0\). For \(0\le i<j,\ i\le h\),
the \(i\)-th term before projection is
\[
  \binom hi (H-H_0)^i H_0^{h-i+j}A
   =\binom hi (H-H_0)^i H_0^{j-i}A
   \quad\text{on }J.
\]
At a distinct mark we used \(H_0^h=1\). At a coincident mark both
sides vanish because \(j-i>0\). The right side has degrees at most
\((k,k)\) in \(U,V\) and is killed by \(\pi\). Every remaining term
belongs to \((X-x,Y-y)^j\) entrywise. Expanding the determinant gives
\[
  \Delta\in (X-x,Y-y)^\mu,\qquad \mu=j\ell_{k-j}.
\]

For completeness, we count this order using a univariate resultant.
The derivative \(F_Y\) is nonzero since \(0<f<p\), and has smaller
\(Y\)-degree than \(F\). By Lemma~\ref{lem:bezout} at most \(2f^2\)
marks of \(I\) have \(F_Y=0\). At each of the others we can choose a
polynomial \(Q\) with \(Q(x)=y\) and
\((X-x)^\mu\mid F(X,Q(X))\). Starting with \(Q=y\), if we have
divisibility to order \(a\ge1\), adding \(c(X-x)^a\) to \(Q\)
changes the coefficient of order \(a\) by \(cF_Y(x,y)\), so it can
be made zero. We also have \((X-x)^\mu\mid\Delta(X,Q(X))\). The
resultant \(\operatorname{Res}_Y(F,\Delta)\) lies in \((F,\Delta)\)
and therefore has a zero of order at least \(\mu\) at \(x\). It is
nonzero since \(F\nmid\Delta\), and the Sylvester determinant bounds
its degree by
\[
  f\deg_X\Delta+f\deg_Y\Delta\le 2fh\ell_k .
\]
The abscissas are distinct, contradicting \eqref{large:tests}.

Take a nonzero kernel vector at \((r,s)\). Represent it by a polynomial
\(A\) of bidegree at most \((k,k)\) over \(L\). Its product with
\(H(r,s)^h\) on \(J\) belongs to \(W_k\) over \(L\), hence is
represented by a polynomial \(B\) of the same degree bounds.
Lemma~\ref{large:square} with all signs \(+1\) now applies by the first
inequality of \eqref{large:tests}. Lemma~\ref{large:class} gives the
conclusion.
\end{proof}

\subsection{Finding a majority on one component}

\begin{lemma}\label{large:majority}
An irreducible curve of bidegree \((1,1)\) contains a set \(T\) of
marks with \(2|T|>n+2\).
\end{lemma}

\begin{proof}
Factor the polynomial from Lemma~\ref{large:curve} over \(K\).
For any \(R\ge24\), a set of more than \(10000+24R\) marks contains
more than \(Rg\) marks on some irreducible factor of bidegree \((g,g)\)
with \(1\le g\le24\). To see this, assign each mark in the set to a
factor through it. The sum of the first degrees is at most \(100\) and
of the second degrees at most \(24\). Some factor of bidegree \((u,v)\)
therefore receives more than \(100u+Rv\ge u^2+v^2\) marks. It shares
them with the polynomial obtained by raising its coefficients to the
\(p\)-th power and interchanging the variables, since \(y_z^p=z\).
This transform is irreducible of bidegree \((v,u)\), as Frobenius is an
automorphism of \(K\). By Lemma~\ref{lem:bezout} the two are associates,
so \(u=v>0\). This argument includes factors in only one variable.

First take \(R=\lfloor p/70\rfloor\). Any two factors as just found,
of common degrees \(f,g\), with respective mark counts
\(|I|>Rf,\ |J|>Rg\), satisfy \eqref{large:tests} with
\((k,j)=(330,165)\). Indeed \(R\ge1428>1322=2(2k+1)\), and
\[
  R-2f\ge p/70-49\ge p/73,\qquad
  \ell_{k-j}\ge308g,\qquad \ell_k\le662g.
\]
The second inequality in \eqref{large:tests} follows from
\(|I|-2f^2>pf/73\), \(165\cdot308>73\cdot662\) and \(2h<p\).
Thus by Lemma~\ref{large:comparison} these factors coincide up to
scalar and have bidegree \((1,1)\).

Since
\[
  10000+24R\le \frac{31p}{70}<\frac{4p}{9}<n ,
\]
there is such a factor \(F\), and comparison with itself shows that
it has bidegree \((1,1)\). Let \(T\) consist of all marks on \(F\).
If \(|T|\le p/18\), more than \(4p/9\) marks remain off \(F\).
Applying the same extraction to these marks gives a factor distinct
from \(F\), contrary to the comparison. Hence \(|T|>p/18\).

If \(2|T|\le n+2\), at least \((n-2)/2=(p-1)/4\) marks remain
off \(F\). This exceeds \(10000+24\cdot402=19648\). Use the
extraction with \(R=402\) to find a factor \(D\) of bidegree
\((g,g)\) carrying \(|J|>402g\) of these marks. Apply the comparison
with \(I=T\), \(f=1\), and \((k,j)=(100,50)\). Now \(2(2k+1)=402\),
and
\[
  |I|-2>p/18-2\ge p/19,\qquad
  \ell_{k-j}\ge78g,\qquad \ell_k\le202g .
\]
Since \(50\cdot78>19\cdot202\), both tests hold. Again \(D\) must
coincide with \(F\), contradicting the choice of \(J\).
\end{proof}

\subsection{Extending the agreement}

\begin{proof}[Proof of Proposition~\ref{large:prime}]
Identify \(T\) in Lemma~\ref{large:majority} with its set of first
coordinates. Choose \(t\in T\) and set
\[
  x_z=(z-t)^{-1},\qquad v_z=(y_z-y_t)^{-1}\quad(z\ne t),
  \qquad x_t=v_t=0 .
\]
These are injective lists with \(v_z=x_z^p\), \(v_z^p=x_z\), and
\[
  (x_z-x_w)^d=(v_z-v_w)^d .
\]
For \(z,w\ne t\) the last assertion follows by applying
\eqref{large:identities} to the numerator and the two denominator
factors of the difference of reciprocals. With one index equal to
\(t\) it follows by taking reciprocals directly.

Write the equation through \(T\) as \(AXY+BX+CY+D=0\).
Subtracting its value at \((t,y_t)\) and dividing by
\((z-t)(y_z-y_t)\) gives
\[
  A+(Ay_t+B)v_z+(At+C)x_z=0\qquad (z\in T\setminus\{t\}).
\]
Here \(Ay_t+B\ne0\), since otherwise two distinct values of \(x_z\)
would give \(At+C=A=0\), forcing all four coefficients to vanish.
Thus \(v_z=a x_z+b\) on \(T'=T\setminus\{t\}\), where \(2|T'|>n\).
Using two such indices gives \(a^d=1\). In particular \(a\ne0\).

Set \(u_z=a x_z+b\) for all \(z\in S\). The two injective lists
\(u,v\) have the same matrix of \(d\)-th powers of differences. We
show they have the same image. For any injective list \(w\) on \(S\)
put
\[
  M(w)_{ij}=(w_i-w_j)^d,\qquad
  \lambda_j(w)=\left(\prod_{i\ne j}(w_j-w_i)\right)^{-1}.
\]
The matrix \(M(w)\) is invertible. Expanding the binomial gives the
product of the square Vandermonde matrix on powers \(0,\ldots,d\),
an antidiagonal matrix with nonzero signed binomial entries since
\(d<p\), and the transpose of the Vandermonde matrix.
Taking the coefficient of \(X^d\) in Lagrange interpolation of
\((w_i-X)^d\) gives
\[
  M(w)\lambda(w)=(-1)^d\mathbf{1}.
\]
Thus \(\lambda_j(u)=\lambda_j(v)\) for each \(j\). At \(j\in T'\),
cancel the common factors from \(T'\setminus\{j\}\) in the reciprocal
weights. This shows that the polynomials
\[
  \prod_{i\notin T'}(X-u_i),\qquad
  \prod_{i\notin T'}(X-v_i)
\]
agree at every \(u_j=v_j\) for \(j\in T'\). Their degree \(n-|T'|\)
is less than \(|T'|\), so they coincide. This proves equality of
the images.

For \(i\in T'\), taking \(p\)-th powers in \(v_i=a x_i+b\) gives
\(a^p(a x_i+b)+b^p=x_i\). Two distinct points suffice to make this
an identity in \(x_i\). For any \(i\in S\) choose \(j\in S\) with
\(v_i=u_j\). Then
\[
  a^p u_i+b^p=x_i=v_i^p=u_j^p=a^p v_j+b^p ,
\]
so \(u_i=v_j\). If \(i\ne j\), the equality \(M(u)_{ij}=M(v)_{ij}\)
would equate a nonzero \(d\)-th power to its negative, since \(d\)
is odd and \(p\ne2\). Hence \(u_i=v_i\) for every index.

At \(t\) this gives \(b=0\). Undoing the reciprocals yields
\(y_z-y_t=a^{-1}(z-t)\) on all of \(S\). For any fixed \(w\ne t\)
in \(S\), every ratio \((z-t)/(w-t)\) is fixed by Frobenius.
Thus \(S\subset t+(w-t)\F_p\), as required.
\end{proof}

\section{Three small prime powers}\label{sec:small}

\begin{prop}\label{prop:small}
Theorem~\ref{thm:gap} holds for \(q=25,27,49\).
\end{prop}
\begin{proof}
We give a finite calculation, specifying the order of search for
reproducibility. Normalize two vertices of a putative noncollinear
clique of size \(m_q+1\) to \(0,1\) by translating and dividing by
their difference. The other vertices belong to
\[
 R=\{x\in E\setminus\{0,1\}:x,\ x-1\text{ are squares}\}.
\]
Call a value possible if it occurs in some such normalized clique.
We delete impossible values until only elements of \(\F_q\) remain.

Possibility is preserved by \(x\mapsto1-x,1/x,x^p\). For inversion,
rescale the clique by \(1/x\), so the old vertex \(1\) becomes \(1/x\).
More generally, if \(x,y\) are distinct remaining vertices in the
same normalized clique then \(y/x\) is possible. Thus when testing
\(x\), form \(G_x=\{y\in R:y/x\in R\}\) using the \emph{current}
set \(R\). Join \(y,z\) in \(G_x\) when \(y/z\in R\), a symmetric
test since \(R\) is inverse-closed. We can delete the entire orbit of
\(x\) under the three maps if \(G_x\) has no clique of size \(m_q-2\).

Here are full instructions for the calculation. Work modulo
\(X^{2e}-\xi(X)\) over \(\F_p\), where the coefficients of \(\xi\)
in ascending order are the base-\(p\) digits of the integer in the
table. Starting at \(1\), multiply by \(X\) and reduce. In each row
the first \(q^2-1\) entries are distinct and nonzero and the next is \(1\).
This verifies the field model and orders the squares by increasing
even exponent, starting at zero. For each test take the first
\(x\in R\) with \(x^q\ne x\). Use the following recursion on a vertex
set \(V\), initially \(G_x\), and a target \(k\), initially \(m_q-2\).

\begin{enumerate}
\item Return true if \(k=0\), false if \(|V|<k\). Put \(T=V\).
\item Strip \(k-1\) independent sets from \(T\) in succession.
For each set start a list with all of the current \(T\). Repeatedly
take the first vertex, remove it from \(T\), and erase it and its
neighbors from the list until the list is empty.
\item For each remaining vertex \(v\) of \(T\) in order, remove \(v\)
from \(V\) and recurse on its neighbors still in \(V\), with target
\(k-1\). Return true upon any success, otherwise false.
\end{enumerate}

Indeed, any \(k\)-clique must meet the residual \(T\), and the branch
on its first vertex there retains the rest of the clique. The counts
include initial and terminal calls.
\[
\begin{array}{crrrrr}
q&\xi\text{ code}&|R|_{\rm initial}&\text{tests}&\text{calls}&|R|_{\rm final}\\
\hline
25&32&155&7&36&23\\
27&4&181&6&42&25\\
49&60&599&26&1947&47
\end{array}
\]
Every test returns false. Only \(\F_q\setminus\{0,1\}\) remains, contrary
to noncollinearity. The formal verification uses packed tables with
its own elimination order.
\end{proof}

\section{Signed marks and fractional linear agreement}\label{sec:marks}

We adjoin one point to the clique from Lemma~\ref{lem:line}. This lets
us choose any point of agreement with a fractional linear map as the
point at infinity. In the resulting coordinates, the other agreements
lie on a line. We bound their number by counting common neighbors on
that line.

\begin{lemma}\label{lem:marks}
Let \(q=p^e\ge 81\) with \(e\ge 2\), and set
\(s=\lfloor\sqrt q\rfloor\). If there is a maximal clique of size
strictly between \(m_q\) and \(q\), there is a set \(S\subset E\) of
\(N=m_q+2\) distinct marks with signs \(\epsilon_z\in\{1,-1\}\)
such that, writing \(y_z=z^q\), we have
\begin{equation}\label{marks:signed}
 (z-t)^d=\epsilon_z\epsilon_t(y_z-y_t)^d
 \qquad (z,t\in S).
\end{equation}
For each invertible fractional linear map \(g\) over \(K\), let
\(M=\#\{z\in S:y_z=g(z)\}\), counting only points where \(g\) is
finite. Then
\begin{align*}
 4M &\le q+2s+1,\\
 M &\le 2s+10 &&(q\ge 243),\\
 M &\le 20 &&(q=81\text{ or }125),\\
 M &\le 41 &&(q=343).
\end{align*}
\end{lemma}

\subsection{Two choices of the point at infinity}

Let \(C\subset E\) be the noncollinear clique of size \(m_q+1\)
given by Lemma~\ref{lem:line}. Choose \(\delta\in E\setminus C\).
The map \(x\mapsto (x-\delta)^{-1}\) sends \(C\cup\{\infty\}\)
to the set of \(N\) finite marks
\[
 S=\{0\}\cup\{(x-\delta)^{-1}:x\in C\}.
\]
Put \(\epsilon_0=1\) and \(\epsilon_z=z^d/(z^q)^d\) for \(z\ne0\).
The latter ratio squares to one since \(2d=q+1\) and
\(z^{q+1}\in\F_q^\times\). For \(z=(x-\delta)^{-1}\) and
\(t=(x'-\delta)^{-1}\), we have \(z-t=(x'-x)zt\).
Taking \(d\)-th powers and using
\((x'-x)^d=((x')^q-x^q)^d\) gives \eqref{marks:signed}.
When either mark is zero the identity follows from the definition of
the sign.

No invertible fractional linear map agrees at all the marks. Indeed,
write such a map as \(g(z)=(az+b)/(cz+f)\) with \(af-bc\ne0\).
Agreement at zero forces \(b=0\), hence \(af\ne0\).
Substituting \(z=(x-\delta)^{-1}\) would then give
\[
 a(x^q-\delta^q)=c+f(x-\delta) \qquad (x\in C).
\]
Subtracting the equation at \(x_0\in C\) and dividing by the
corresponding difference for \(x_1\ne x_0\) in \(C\) shows that
\((x-x_0)/(x_1-x_0)\) is fixed by the \(q\)-power map for every
\(x\in C\). This would put \(C\) on an affine \(\F_q\)-line.

Now fix any \(g(z)=(az+b)/(cz+f)\) with \(af-bc\ne0\).
For \(M\le 2\) all the bounds hold, so take three distinct marks
\(u,\alpha,\beta\) of agreement. Send \(u\) to infinity
and normalize the other two marks to \(0,1\) by putting
\begin{equation}\label{marks:normalize}
 L(z)=\frac{1}{z-u},\qquad
 X(z)=\frac{L(z)-L(\alpha)}{L(\beta)-L(\alpha)}
 \qquad (z\in S\setminus\{u\}).
\end{equation}
The values of \(L\) on this domain are distinct and form an ordinary
clique. In fact
\[
 L(z)-L(t)=\frac{t-z}{(z-u)(t-u)}.
\]
In the \(d\)-th power, the sign from the numerator in
\eqref{marks:signed} is \(\epsilon_t\epsilon_z\), and the denominator
gives the same sign since \(\epsilon_u^2=1\). Thus the difference
and its \(q\)-th power have equal \(d\)-th powers. Dividing differences
by \(L(\beta)-L(\alpha)\) preserves this identity, so the values of \(X\)
also form a clique.

For \(z\ne u\), agreement is now equivalent to
\[
 (a-cy_u)L(z)^q=(cu+f)L(z)+c .
\]
Indeed, this follows by clearing denominators and using
\(y_u(cu+f)=au+b\). A pole of \(g\) cannot satisfy the
cross-multiplied equation since \(af-bc\ne0\).
Both coefficients of \(L(z)^q\) and \(L(z)\) are nonzero, as
\((a-cy_u)(cu+f)=af-bc\). Subtract the equation at \(\alpha\) and
divide by the corresponding difference at \(\beta\).
The resulting condition is exactly \(X(z)^q=X(z)\), even though the
coefficients of \(g\) were allowed to lie in \(K\).

Write the normalized clique as \(A\cup V\), where
\(A\subset\F_q\) and \(V\subset E\setminus\F_q\). With \(r=|A|\)
and \(j=|V|\), we have
\begin{equation}\label{marks:counts}
 M=r+1,\qquad r+j=m_q+1,\qquad j>0 .
\end{equation}
Here \(u\) accounts for the extra agreement, and \(j>0\) follows
from the impossibility of agreement on all of \(S\).

\subsection{Common neighbors on the line}

Let \(\chi\) be the quadratic character of \(\F_q\), with
\(\chi(0)=0\). For \(v\in V\), put
\[
 f_v(T)=(T-v)(T-v^q)\in\F_q[T],\qquad
 h_v(t)=\chi(f_v(t))\qquad(t\in\F_q).
\]
The quadratic \(f_v\) has no root in \(\F_q\). Identifying the two
signs with their images in \(E\), we have
\[
 h_v(t)=(t-v)^{(q^2-1)/2}
       =\left(\frac{t-v^q}{t-v}\right)^d.
\]
In particular \(h_v=1\) on \(A\). The fraction on the right is
injective in \(t\), since \(v\ne v^q\), and it never takes the
value \(1\). At most \(d-1=(q-1)/2\) of its values can be
\(d\)-th roots of unity. Counting the signs as integers gives
\[
 r\le (q-1)/2,\qquad \sum_{t\in\F_q}h_v(t)\le -1 .
\]
Consequently \(j\ge 2\) if \(q\equiv1\pmod4\) and \(j\ge3\) if
\(q\equiv3\pmod4\). In the former case \(d\) is odd, so the
nonzero difference \(v-v^q\), negated by the \(q\)-power map,
cannot be a clique difference. Thus in either case there exist
\(v,w\in V\) with \(w\notin\{v,v^q\}\).

For every such pair we claim
\begin{equation}\label{marks:count}
 \sum_{t\in\F_q}h_v(t)h_w(t)\le H,\qquad H=2s-1 .
\end{equation}
The monic quartic \(F=f_v f_w\) has four distinct roots over \(E\),
in two disjoint conjugate pairs. The curve \(Y^2=F(T)\) is
geometrically integral since \(F\) is not a square over \(K(T)\).
It is smooth at finite points by squarefreeness and odd
characteristic. Complete the double cover of the projective line
using \(U=1/T\) and \(W=Y/T^2\). The equation
\(W^2=U^4F(1/U)\) gives two smooth rational points \(W=\pm1\)
over \(U=0\). The resulting curve is projective since the map to
the projective line is finite. It has genus one. Indeed,
\(dT/Y\) is regular and nowhere zero, as seen from
\(2\,dY/F'(T)\) at a branch point and \(-dU/W\) at infinity.
The ratio of any regular differential to this one is a regular
function on a projective integral curve, hence constant over \(K\).

Choosing either point at infinity as origin, we can apply Hasse's
bound as in Theorem~V.1.1 of Silverman\refn{15}. Counting the two points at infinity
and the points over \(t\in\F_q\) gives
\[
 q+2+\sum_{t\in\F_q}h_v(t)h_w(t)\le q+1+2\sqrt q .
\]
The sum is odd, being a sum of \(q\) signs. Adding one to it
therefore gives an even integer at most \(2\sqrt q\), proving
\eqref{marks:count}.

Every \(t\in A\) contributes four to the following nonnegative sum.
Using the two individual sign bounds and \eqref{marks:count} gives
\begin{equation}\label{marks:two}
 4r\le\sum_{t\in\F_q}(1+h_v(t))(1+h_w(t))
      \le q-2+H=q+2s-3 .
\end{equation}
This proves \(4M\le q+2s+1\).

\subsection{A shifted second moment}

Set \(B(t)=\sum_{v\in V} h_v(t)\). For fixed \(v\in V\), at most
\(\ell=2\) choices of \(w\in V\) are excluded from
\eqref{marks:count}, and we may take \(\ell=1\) if
\(q\equiv1\pmod4\). Each excluded pair contributes at most \(q\).
Expanding the square and summing over ordered pairs gives
\[
 \sum_{t\in\F_q} B(t)^2\le j\bigl(jH+\ell(q-H)\bigr),\qquad
 \sum_{t\in\F_q} B(t)\le -j .
\]
Since \(B(t)=j\) on \(A\), a positive shift increases the contribution
from \(A\) while the cross term in the full sum is nonpositive.
For \(\lambda,\mu\ge0\), expand
\(\sum_{t\in\F_q}(\lambda B(t)+\mu j)^2\), bound it below by
\(r(\lambda+\mu)^2j^2\), and divide by \(j>0\). This gives
\begin{equation}\label{marks:moment}
 r(\lambda+\mu)^2j\le \lambda^2\bigl(jH+\ell(q-H)\bigr)
                       +(\mu^2q-2\lambda\mu)j .
\end{equation}

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:marks}]
For \(q\ge243\), we have \(10s<q\). By
\eqref{marks:counts} and \eqref{marks:two},
\[
 j\ge (q+9-2s)/4>q/5 .
\]
Taking \(\lambda=1\), \(\mu=0\), \(\ell=2\) in \eqref{marks:moment} yields
\[
 M=r+1\le 2s+\frac{2(q-H)}{j}<2s+10 .
\]
For \(q=343\), this same estimate for \(r\) reads
\(r\le35+616/j\). Here \(r+j=174\) and \eqref{marks:two}
gives \(r\le94\), so \(j\ge80\). We obtain \(r\le42\),
whence \(j\ge132\) and \(r\le35+616/132<41\). Thus \(M\le41\).

For \(q=81,125\) we use \(\lambda=5\), \(\mu=1\), \(\ell=1\), giving
\[
 36r\le25H+q-10+\frac{25(q-H)}{j}.
\]
At \(q=81\) we have \(r+j=42\) and \(r\le24\) by
\eqref{marks:two}. Thus \(36r\le496+1600/18<36\cdot20\).
At \(q=125\) we have \(r+j=64\) and \(r\le36\). First
\(36r\le640+2600/28<36\cdot21\), giving \(r\le20\) and
\(j\ge44\). Now \(36r\le640+2600/44<36\cdot20\).
In both cases \(M=r+1\le20\), as required.
\end{proof}

\section{How many marks can lie on one curve?}\label{sec:contact}

We sharpen the determinant comparison of Lemma~\ref{large:comparison}.
For small characteristics we need the vanishing orders of \emph{all}
columns. The improvement comes from a second filtration, this time
on their leading coefficients.

\begin{lemma}\label{lem:contact}
Under the hypotheses on the marks in Lemma~\ref{lem:marks}, let \(M\)
count those for which \((z,y_z)\) lies on a given irreducible curve
\(D\) of bidegree \((v,v)\), \(2\le v\le\theta=(p+1)/2\). Then
\[
 M\le v\max\{17\theta,2\lfloor\sqrt q\rfloor+2\theta+10\}.
\]
At \(q=125\), \(v=2\), we have \(M\le48\).
At \(q=343\) the respective bounds for \(v=2,3,4\) are \(77,122,161\).
\end{lemma}

\begin{proof}
Write \(h=(q-1)/2\). For distinct marks \((x,y),(u,w)\) on \(D\),
\[
       \epsilon_u((x-u)(y-w))^h=\epsilon_x
\]
by \eqref{marks:signed} and \(y-w=(x-u)^q\).
Fix integers \(k,b\ge0\). Write
\[
 L_i=(i+b+1)(i+1)-(i+b+1-v)_+(i+1-v)_+,\quad L=L_k ,
\]
where \(t_+=\max(t,0)\). Let \(V_i\) be the evaluations on these \(M\)
points of polynomials in \(U,W\) of bidegree at most \((i+b,i)\).
The dimension is at most \(L_i\), by factoring out multiples of \(D\).
We show that the following two inequalities cannot hold together.
\begin{align}
 M&>v(4k+2b+2),\label{contact:first}\\
 M B&>2vhL,\qquad
 B=\sum_{j=1}^k L_{k-j}
       +\sum_{i=0}^k (2L-1-L_{k+i})_+ .\label{contact:second}
\end{align}
Indeed, \eqref{contact:first} and Lemma~\ref{lem:bezout} give
\(\dim V_i=L_i\) for \(0\le i\le k\).
Let \(H=(X-U)(Y-W)\), and use \(\epsilon\) for the diagonal operator
with entries \(\epsilon_u\). On the moving copy \((X,Y)\) of \(D\) consider
\[
             V_k\longrightarrow K^M/V_k,\qquad
             A\longmapsto \epsilon H^h A\bmod V_k .
\]
If there is a nonzero kernel at the generic point, Lemmas~\ref{large:square}
and~\ref{large:class}, with both curves equal to \(D\), give \(v=1\)
since \(v<p\). Otherwise some \(L\)-row minor is nonzero on \(D\).
It has bidegree at most \((hL,hL)\).

Fix a marked center \((x,y)\), choose one branch there and expand in a
local parameter on the normalization. Put \(H_0=(x-U)(y-W)\).
The subspaces \(H_0^j V_{k-j}\), \(0\le j\le k\), form a decreasing
filtration of dimensions \(L_{k-j}\), by the same divisibility argument
as in Lemma~\ref{large:comparison}. Choose an adapted basis. A column
of depth \(j\) comes from \(H_0^j A\), \(A\in V_{k-j}\). In expanding
\(H^h\) about \(H_0\), every term of index \(i<j\), after multiplication
by \(\epsilon H_0^j A\), agrees on the index points with
\[
             \epsilon_x\binom hi (H-H_0)^i H_0^{j-i}A .
\]
This holds even at the center and is killed by the quotient. Thus the
column has order at least \(j\).

For a coefficient of order \(j+t\), \(t\ge0\), only indices
\(j\le i\le j+t\) can still contribute. Use the coefficient before
projection. Changing the representative by an element of \(V_k\)
changes its product with \(H_0^t\) by an element of \(V_{k+t}\).
Off the center, multiplication
of this coefficient by \(H_0^t\) gives an element of the restriction
of \(V_{k+t}\), since \(H_0^{j+t-i}(H-H_0)^i A\) has the required
bidegree. For all \(t\le i_0\) we can use the common multiplier
\(H_0^{i_0}\). Its only possible zero among index points is the center.
The inverse image of the restriction of \(V_{k+i_0}\) off the center
under this multiplication and restriction has dimension at most
\(1+L_{k+i_0}\) and contains \(V_k\).
Thus in the quotient all coefficients with excess \(t\le i_0\)
together span at most \(1+L_{k+i_0}-L\) dimensions.

A nonzero term in the multilinear expansion of the determinant needs \(L\)
independent coefficient vectors. Their depths sum to \(\sum_{j=1}^k L_{k-j}\).
For each \(i_0=0,\ldots,k\), at least \((2L-1-L_{k+i_0})_+\) of
their excesses must exceed \(i_0\). Summing gives order at least \(B\).
The resulting \(M\) zeros, counted on the normalization, contradict
Lemma~\ref{lem:bezout} and \eqref{contact:second}.

The exceptional bounds follow by substitution. The last column gives
the least \(M\) for which both tests succeed.
\[
\begin{array}{c|c|rr|rr|r}
q&v&k&b&L&B&M\\ \hline
125&2&5&1&22&116&49\\
343&2&9&0&36&316&78\\
343&3&9&0&51&428&123\\
343&4&9&1&68&575&162
\end{array}
\]
For the general bound set \(C=\max\{17\theta,2\lfloor\sqrt q\rfloor+
2\theta+10\}\) and suppose \(M>vC\). Choose \(k=\lfloor(C-2)/4\rfloor\)
and \(b=0\). Then \(k\ge v\), \eqref{contact:first} holds and
\(L=v(2k+2-v)\). Since \(L_{i+1}-L_i\le2v\), we have
\[
 B\ge \sum_{j=1}^k(L-2vj)_+
         +\sum_{i=0}^k(L-1-2vi)_+
 \ge \frac{L(2k+1-v)}{2}.
\]
For the last inequality put \(a=2k+2-v\). Retaining \(j=1,\ldots,t-1\)
and \(i=0,\ldots,t-1\) if \(a=2t\) gives \(2vt^2-t\).
For \(a=2t+1\) retain \(j=1,\ldots,t\) and \(i=0,\ldots,t\),
giving \(v(2t^2+2t+1)-t-1\). Both are at least \(va(a-1)/2\).
Finally \(C-2v-3\ge 2\lfloor\sqrt q\rfloor+7>2\sqrt q\).
Thus \(C(C-2v-3)>4(q-1)=8h\) and \(C\le4k+5\), so
\(C(2k+1-v)>4h\). This proves \eqref{contact:second} as well.
\end{proof}

\section{Relations from the digits of the exponent}\label{sec:digits}

Return to the signed set \(S\) of Lemma~\ref{lem:marks}. We explain
how a single equality of powers gives many low-degree relations.
Set \(\theta=(p+1)/2\), \(\beta=(p-1)/2\). For \(h\ge0\) let \(J_h\)
consist of the integers whose base-\(p\) digits are bounded by those
of \(h\), digit by digit. Write
\[
 W=\Span_K\{Z^i:i\in J_d\},\qquad I=\{i\in J_d:i+1\in J_d\}.
\]

\begin{lemma}\label{lem:pairs}
For \(i\in I\) there are unique \(A_i,B_i\in W\) satisfying
\[
 A_i(z)=\epsilon_z y_z^i,\qquad B_i(z)=\epsilon_z y_z^{i+1}
       \qquad(z\in S).
\]
Each of the two families is linearly independent. We have
\(|I|\ge\theta^e\), and for \(p=3\) we have \(|I|\ge5\cdot2^{e-2}\).
For each \(t\in S\) the pairs span, over \(K\), the pair
\[
 (L_t,\ y_tL_t+(Z-t)^d),\qquad
 L_t(z)=\epsilon_z\epsilon_t(y_z-y_t)^{d-1}.
\]
\end{lemma}
\begin{proof}
By factoring \((1+X)^d\) into powers of \(1+X^{p^j}\), the
nonzero coefficients have indices precisely in \(J_d\).
Form the two evaluation matrices with columns \((z^i)_z\) and
\((\epsilon_z y_z^i)_z\) respectively, indexed by \(i\in J_d\).
Both have full column rank since \(N>d\).
By \eqref{marks:signed}, either matrix times the same invertible
antidiagonal matrix of signed binomial coefficients times its own
transpose gives the same matrix of differences raised to \(d\).
Its image is therefore the column space of each evaluation matrix.
This proves the representation and independence assertions.

The units digit of \(d\) is \(\theta\), the other \(e-1\) digits
are \(\beta\). Thus \(I\) contains \(J_{d-1}\), of size \(\theta^e\).
For \(p=3\) we may also take digits \(2,0\) in the two lowest positions
and \(0\) or \(1\) elsewhere, since the carry is allowed. Finally,
expand \(\epsilon_t(Y-y_t)^{d-1}\) using \(J_{d-1}\) and take the
corresponding combination of pairs. Its second member minus \(y_t\)
times its first agrees with \((Z-t)^d\) on the marks by
\eqref{marks:signed}, hence identically.
\end{proof}

At stage \(j\), \(1\le j<e\), write
\[
 b=p^{e-j},\quad a_j=(p^j+1)/2,\quad m=(b-1)/2,\quad P_b=b+m.
\]
Replace \(Z^{i+p^j l}\), \(0\le i<p^j\), by \(Z^iU^l\), retaining
the same letters for the polynomials so obtained. Their degrees in
\(Z,U\) are bounded by \(a_j,m\), and the \(U\)-support lies in
\(J_m\). Regard
\[
 C_{i,j}=U^b A_i-B_i
\]
as a row of coefficients in \(K[Z]\) indexed by powers of \(U\).
The two blocks of coefficients are disjoint. The rows and their
\(K[Z]\)-linear combinations vanish at \((Z,U)=(z,z^{p^j})\).
For the pair at \(t\) we obtain the row
\[
 (U-t^{p^j})^m
 \bigl((U-t^{p^j})^{m+1}L_t-(Z-t)^{a_j}\bigr),
\]
since \(d=a_j+p^jm\). Indeed the split sends \((Z-t)^d\) to
\((Z-t)^{a_j}(U-t^{p^j})^m\) because \(a_j<p^j\), and
\(U^b-y_t=(U-t^{p^j})^b\). Even the expression in parentheses vanishes
at every mark, including \(t\).

\begin{lemma}[Degree count]\label{lem:rows}
A polynomial row module generated by finitely many rows over \(K[Z]\)
has a basis with independent leading coefficient vectors. If the basis
degrees are \(e_1,\ldots,e_r\), the dimension over \(K\) through degree
\(M\) is \(\sum_i(M+1-e_i)_+\). If the given generators have degree
at most \(M\), then so does every row of this basis.

If a \(D\)-dimensional space \(V\) of rows generates a module of rank
\(r\), the span of \(V,ZV,\ldots,Z^t V\) has dimension at least
\(D+tr\).
\end{lemma}
\begin{proof}
In a dependence of leading vectors choose a participating row of
largest degree. Cancel its leading vector by polynomial multiples
of the others and discard zero rows. The sum of one plus the degree
over nonzero rows decreases. At termination, every nonzero combination
has degree equal to the largest degree of its individual terms.
This proves freeness and the dimension formula.

Write \(V_j=\sum_{i=0}^j Z^i V\), \(V_{-1}=0\). Multiplication by
\(Z\) maps \(V_j/V_{j-1}\) onto \(V_{j+1}/V_j\). The successive
increments are nonincreasing. Since \(V\) contains \(r\) rows
independent over \(K(Z)\), we have \(\dim V_j\ge(j+1)r\) for every
\(j\). No increment can therefore fall below \(r\).
\end{proof}

\section{When the parameter is the square of a prime}\label{sec:square}

\begin{prop}\label{square:exclusion}
For \(q=p^2\) with \(p\ge11\) prime, there is no signed set of marks
satisfying the conclusions of Lemma~\ref{lem:marks}.
\end{prop}

Suppose such a set \(S\) exists. Put
\[
 a=\frac{p+1}{2}\ge6,\qquad \beta=a-1,\qquad P=p+\beta=3a-2.
\]
Since \(q\equiv1\pmod4\), we have \(d=p\beta+a\) and \(N=d+2\).
In particular
\begin{equation}\label{square:size}
 N-P=p(a-2)+3\ge3p,\qquad N-P-a^2=a(a-5)+5>0.
\end{equation}
Lemma~\ref{lem:marks} bounds the number of marks satisfying any one
invertible fractional linear relation \(z^{p^2}=g(z)\) by
\((p+1)^2/4=a^2\). Thus such a relation cannot hold on \(N-P\) marks.

Here the first digit split is also the last. Write \(X,T\) for the
first-stage variables \(Z,U\) of Section~\ref{sec:digits}. We use
\(T=X^p\) at the marks to sharpen the rank bound for the rows.
The resulting degree bound forces a row linear in \(X\). Its zero set
contains a graph on which we can count the roots of the other rows.

\subsection{Rows in two blocks}

A mark now has coordinates \((z,z^p)\).
By Lemma~\ref{lem:pairs}, the rows at this stage span a \(K\)-space
\(V\) of dimension at least \(a^2\). Each row vanishes on all the marks
and has the form
\begin{equation}\label{square:blocks}
 C=T^p A-B,\qquad
 \deg_X A,\deg_X B\le a,\qquad \deg_T A,\deg_T B\le\beta.
\end{equation}
Indeed \(d\) has digits \(a,\beta\) starting with the units digit, and
the indices with both digits at most \(\beta\) give \(a^2\) independent
pairs. The two blocks of \(T\)-exponents \(0,\ldots,\beta\) and
\(p,\ldots,P\) are disjoint, so passing from pairs to rows preserves
independence.

The module \(\mathcal M=K[X]V\) retains these two blocks and the
vanishing conditions. Take a reduced basis \(b_1,\ldots,b_r\) as in
Lemma~\ref{lem:rows}, with \(e_i=\deg_X b_i\) and \(H=\sum_i e_i\).
A row independent of \(X\) would have degree at most \(P<N\) in \(T\)
and vanish at the \(N\) distinct values \(z^p\), so would be zero.
The dimension of the part of \(\mathcal M\) of \(X\)-degree at most \(a\)
is \((a+1)r-H\), and this part contains \(V\). Thus
\begin{equation}\label{square:height}
 1\le e_i\le a,\qquad
 \sum_i(e_i-1)=H-r\le a(r-a),\qquad r\ge a.
\end{equation}

\begin{lemma}\label{square:rank}
The rank \(r\) is either \(a\) or \(a+1\).
\end{lemma}

\begin{proof}
Let \(\mathcal W\) be the part of \(\mathcal M\) of \(X\)-degree below
\(p\), and \(\mathcal D\) the space of all polynomials of \(X\)-degree
below \(p\) supported on the two blocks and vanishing on the marks.
By Lemma~\ref{lem:rows} and \eqref{square:height},
\[
 a^2+(a-2)r\le \dim_K\mathcal W=pr-H
 \le \dim_K\mathcal D=2ap-N=2a^2-3.
\]
For the dimension of \(\mathcal D\), substituting \(T=X^p\) takes the
allowed monomials to distinct powers of \(X\) in two intervals of length
\(ap\), starting at \(0\) and \(p^2\). As \(ap-N=a-3\ge0\), the first
interval contains \(0,\ldots,N-1\), so the \(N\) evaluation conditions
are independent.

If \(r\ge a+2\), the lower bound is already \(2a^2-4\) at \(r=a+2\)
and increases by \(a-2>1\) per further row. Hence \(r=a+2\),
\(\mathcal W\) has codimension at most one in \(\mathcal D\), and
\(H\le3a+2<2p\). We exploit this small codimension by multiplying rows
by \(X\) and replacing \(X^p\) in the highest term by \(T\).

For \(w\in\mathcal W\), let \(c(w)\in K[T]\) be its coefficient of
\(X^{p-1}\). The image of \(c\) has dimension at least \(r\), since
the rows \(X^{p-1-e_i}b_i\) give the independent leading coefficients
of the reduced basis. Require the coefficients of \(T^\beta,T^P\) in
\(c(w)\) to vanish. On this subspace the polynomial
\[
 w^+=Xw+(T-X^p)c(w)
\]
belongs to \(\mathcal D\). The term of degree \(p\) in \(X\) cancels,
\(Tc(w)\) stays in the two blocks, and \(T-X^p\) vanishes at each mark.
Requiring \(w^+\in\mathcal W\) imposes at most one more linear condition.
The image \(\mathcal U\) of \(c\) on the resulting subspace therefore
satisfies
\begin{equation}\label{square:carry}
 \dim_K\mathcal U\ge r-3=a-1,\qquad
 (T-X^p)\mathcal U\subseteq\mathcal M.
\end{equation}
The inclusion follows by subtracting \(Xw\) from \(w^+\).

Let \(\mathcal R\) be the \(K(X)\)-span of \(\mathcal M\) in \(K(X)[T]\)
and denote classes modulo this vector space by brackets. We have
\(\dim_{K(X)}\mathcal R=r\), and \eqref{square:carry} gives
\[
 [TC]=X^p[C]\qquad(C\in\mathcal U).
\]
We will adjoin polynomials of \(X\)-degree below \(p\) to \(\mathcal W\).
Any \(K\)-space of such polynomials whose \(K(X)\)-span has dimension
\(h\) has \(K\)-dimension at most \(ph\). Indeed one can project
injectively on that span to \(h\) suitably chosen \(T\)-coefficients,
each with at most \(p\) coefficients in \(X\).

First, \(\mathcal U\cap T\mathcal U=0\). Otherwise take
\(0\ne C\in\mathcal U\) with \(TC\in\mathcal U\) and adjoin
\[
 X^i T^j C\qquad(0\le i<p,\ 0\le j\le2).
\]
Their classes are \(X^{i+pj}[C]\), using the bracket identity for
both \(C\) and \(TC\). Thus the enlarged space has rank at most \(r+1\).
These \(3p\) polynomials are independent over \(K\) modulo
\(\mathcal W\). Indeed a combination lying in \(\mathcal W\) evaluates
to \(C(z^p)h(z)=0\) at every mark, where the coefficients of \(h\) in
degrees \(0,\ldots,3p-1\) are the coefficients of the combination.
Since \(\deg C\le P\), at least \(N-P\ge3p\) values \(C(z^p)\) are
nonzero, forcing \(h=0\). We get \(pr-H+3p\le p(r+1)\), contrary
to \(H<2p\).

Now a \(K\)-basis of \(\mathcal U\oplus T\mathcal U\) stays independent
over \(K(X)\), since its elements lie in \(K[T]\). Its size is at least
\(2a-2>r+1\). Its image modulo \(\mathcal R\) therefore spans at least
two dimensions over \(K(X)\), and the bracket identity shows that
the classes from \(\mathcal U\) alone span this image. Choose \(C,D\)
in \(\mathcal U\) with independent classes. Adjoin to \(\mathcal W\)
the \(p\) shifts by \(1,X,\ldots,X^{p-1}\) of each of \(C,TC,D,TD\).
Their classes are \(X^j[C]\) and \(X^j[D]\) for \(0\le j<2p\).
They are independent over \(K\) by the \(K(X)\)-independence of
\([C],[D]\), while the rank increases by at most two. This gives
\(pr-H+4p\le p(r+2)\), the same contradiction.
\end{proof}

\subsection{Restriction to a graph}

By Lemma~\ref{square:rank} and \eqref{square:height}, \(H-r\le a<r\)
if \(r=a+1\), and \(H=r\) if \(r=a\). Thus some \(b_i\) has
\(X\)-degree one. Write it as \(h(T)F(X,T)\), where
\[
 F=f(T)X+g(T)\quad\text{is irreducible},\qquad u=\deg_T F\le P.
\]
This is obtained by removing the common factor of the two coefficients
in \(K[T]\). Write \(M\) for the number of marks on \(F=0\). Since
\(\deg h\le P-u\), we have \(M\ge N-P+u\).

To restrict a row \(C\) of \(X\)-degree at most \(b\) to \(F=0\), set
\[
 \rho_b(C)=f(T)^b C\bigl(-g(T)/f(T),T\bigr)\in K[T].
\]
This \(K[T]\)-linear map satisfies
\[
 \deg\rho_b(C)\le\deg_T C+bu,\qquad
 \rho_b(C)\equiv f^b C\pmod F.
\]
The congruence follows term by term from \(fX\equiv-g\pmod F\). It gives
\(\rho_b(C)=0\) exactly when \(F\mid C\), since \(F\) is prime and
divides no nonzero element of \(K[T]\). Also every common zero of
\(F,C\) gives a root of \(\rho_b(C)\) at its \(T\)-coordinate. It follows
that
\begin{equation}\label{square:cost}
 N-P+u\le M\le P+ue_i\qquad\text{whenever }F\nmid b_i.
\end{equation}

\begin{lemma}\label{square:factor}
We have \(u>a\), and fewer than \(a\) of the reduced basis rows are
divisible by \(F\).
\end{lemma}

\begin{proof}
First \(u>1\). Otherwise the nonzero polynomial \(F(X,X^p)\) has degree
at most \(p+1\), yet has at least \(N-P\ge3p\) roots. Here and below,
substitution \(T=X^p\) is injective on polynomials of \(X\)-degree
below \(p\), since the exponents \(i+pj\) are distinct for \(0\le i<p\).

Suppose \(u\le a\). By \eqref{square:cost}, a basis row not divisible
by \(F\) would give
\(N-2P\le u(e_i-1)\le a(a-1)\), whereas
\[
 N-2P-a(a-1)=a^2-7a+7=(a-6)(a-1)+1>0.
\]
Thus \(F\) divides all basis rows and hence every \(C\in V\) in
\eqref{square:blocks}.
We have \(T^p\rho_a(A)=\rho_a(B)\), so
\(\deg\rho_a(A)\le au+\beta-p=a(u-1)\). Record the coefficients
of \(\rho_a(A)\) through this degree, together with the coefficients
of \(X^iT^j\) in \(A\) for \(0\le i\le a\) and \(u\le j\le\beta\).
These linear data determine \(C\). In fact, if they vanish, then
\(F\mid A\) and \(\deg_T A<u\), so \(A=0\). Now \(B(X,X^p)\)
has degree at most \(a+p\beta=d<N\) and vanishes on \(S\), giving
\(B=0\) by injectivity. Counting the recorded coefficients now gives
the contradiction
\[
 a^2\le\dim_K V\le a(u-1)+1+(a-u)(a+1)=a^2+1-u<a^2.
\]

Let \(s\) count the divisible basis rows. Over \(K(X)\), consider
all multiples of \(F\) in \(K(X)[T]\) supported in the enlarged blocks
\(0,\ldots,a\) and \(p,\ldots,P\). The \(a\) upper coefficients determine
such a multiple, because a nonzero multiple has \(T\)-degree at least
\(u>a\). If \(s\ge a\), the \(s\) independent rows form a basis of this
space and projection onto the upper block is an isomorphism. In
particular the coefficient of \(T^a\) is always zero, as it vanishes on
each basis row.

Choose the multiple with upper block \(T^p\), and write it as \(T^p+B_0\).
If \(B_0\) has positive degree \(j\) in \(T\), then \(1\le j\le a-1\).
Multiplication by \(T^{a-j}\) keeps both blocks in the enlarged range
but produces a nonzero coefficient of \(T^a\). Hence \(B_0\in K(X)\).
Clearing denominators gives
\[
 h_1(X)T^p+h_0(X)=FQ,\qquad h_1\ne0,\quad Q\in K[X,T].
\]
In particular \(u\le p\) and \(\deg_T Q=p-u<u\). Differentiation in
\(T\) gives \(F\mid (\partial_T F)Q\) in characteristic \(p\).
Since \(F\nmid Q\), we have \(F\mid\partial_T F\), so \(\partial_T F=0\)
by degree. Thus \(u=p\) and
\[
 F=l_1(X)T^p-l_0(X)
\]
for polynomials \(l_0,l_1\) of degree at most one, with \(l_1\ne0\).
They are linearly independent, since proportionality would either
factor \(F\) or give \(\deg_X F=0\). In particular they have no common
zero. All \(M\) marks on \(F=0\) therefore satisfy the invertible
fractional linear relation \(z^{p^2}=l_0(z)/l_1(z)\). This contradicts
\eqref{square:size} and the agreement bound.
\end{proof}

\subsection{The degrees of the remaining rows}

Write \(s\) for the number of basis rows divisible by \(F\), and
\(t=r-s\) for the number of others. Dividing the \(s\) rows by \(F\)
leaves independent polynomials over \(K(X)\) of \(T\)-degree at most
\(P-u\). Consequently \(u+s\le P+1\). Put
\[
 G=N-2P=2a^2-8a+7=(a-1)(2a-7)+a>0.
\]
Each of the \(t\) other rows satisfies \(u(e_i-1)\ge G\) by
\eqref{square:cost}. Hence \eqref{square:height} gives
\[
 tG\le u\sum_i(e_i-1)\le ua(r-a).
\]
As \(s<a\) by Lemma~\ref{square:factor}, we have \(t\ge1\), forcing
\(r=a+1\) by Lemma~\ref{square:rank}. Now \(t\ge2\) and
\(u\le P+1-s=2(a-1)+t\). Combining these inequalities yields
\[
 t\bigl((a-1)(2a-7)+a\bigr)\le a\bigl(2(a-1)+t\bigr),
 \qquad t(2a-7)\le 2a.
\]
Since \(a\ge6\), we have \(3(2a-7)>2a\), so \(t=2\) and \(a\le7\).
Then \(u\le2a\). For each of these two rows,
\[
 2a(e_i-1)\ge G=2a(a-4)+7,\qquad e_i-1\ge a-3.
\]
Their combined contribution is at least \(2(a-3)\), while the entire
sum in \eqref{square:height} is at most \(a\). This excludes \(a=7\)
and gives equality for \(a=6\). Thus \(p=11\), \(P=16\), \(N=63\).
Five basis rows are linear in \(X\) and divisible by \(F\), and the
two others have \(X\)-degree four.

\subsection{Two quartics in characteristic 11}

\begin{proof}[Proof of Proposition~\ref{square:exclusion}]
It remains to rule out the degree pattern just obtained. Write the
five linear rows as \(F H_i(T)\). The \(H_i\) are independent over
\(K\) and have degree at most \(16-u\). The \(T\)-coordinates of the
\(63-M\) marks off \(F=0\) are common roots of all five. After dividing
out the corresponding distinct linear factors, five independent
polynomials remain. In particular
\[
 5\le 17-u-(63-M),\qquad 51+u\le M\le16+4u,
\]
where the upper bound follows from \eqref{square:cost} for either
quartic. Since \(u\le12\), this forces \(u=12\) and \(M=63\).

The \(H_i\) now span all of \(K[T]\) through degree four. Thus both
\(F\) and \(T^4F\) have \(T\)-support in \(0,\ldots,5\) and
\(11,\ldots,16\). The second condition excludes exponents \(2,\ldots,5\)
in \(F\). As \(\deg_T F=12\), we may write
\[
 F=T^{11}A_*-B_*,\qquad A_*\ne0,
 \qquad \deg_T A_*,\deg_T B_*\le1.
\]
Both coefficients also have \(X\)-degree at most one.

Let \(L\) be the two-dimensional \(K\)-span of the quartics. No nonzero
element of \(L\) is divisible by \(F\). Indeed any such multiple of
\(T\)-degree at most \(16\) is a \(K[X]\)-linear combination of the five
linear rows, since its quotient has \(T\)-degree at most four.
This would contradict independence of the reduced basis.

For \(C=T^{11}A-B\in L\), eliminate the upper block by forming
\[
 J(C)=A_*C-AF=AB_*-A_*B .
\]
This polynomial has \(X\)-degree at most five and \(T\)-degree at most
six. It vanishes on all the marks and is nonzero when \(C\ne0\),
since the prime \(F\) divides neither \(A_*\) nor such a \(C\).
To apply the root bound after substituting \(T=X^{11}\), it suffices
to lower the \(T\)-degree by one.

Consider the linear map
\[
 L\oplus L\longrightarrow K[T],\qquad
 (C,D)\longmapsto \rho_4(TC+D).
\]
Each image has degree at most \(17+4\cdot12=65\) and vanishes at
all \(63\) distinct values \(z^{11}\), because all the marks lie on
\(F=0\). Such polynomials are multiples of
\(\prod_{z\in S}(T-z^{11})\) by polynomials of degree at most two,
so the image has dimension at most three. The domain has dimension
four. Take a nonzero pair in the kernel, giving \(F\mid TC+D\).
We must have \(C\ne0\), since \(F\mid D\) would force \(D=0\).
Now
\[
 TJ(C)+J(D)\equiv A_*(TC+D)\equiv0\pmod F.
\]
The left side has \(T\)-degree at most seven, below \(12\), and hence
is identically zero. Thus \(\deg_T J(C)\le5\). Substitution \(T=X^{11}\)
gives a nonzero polynomial of degree at most \(5+11\cdot5=60\) with
\(63\) distinct roots, a contradiction.
\end{proof}

\section{Successive digit shifts for higher powers}\label{sec:higher}

\begin{prop}\label{prop:higher}
Let \(q=p^e\ge81\), where \(e\ge3\) and \(q\ne125\).
There is no signed set of marks satisfying the conclusions of
Lemma~\ref{lem:marks}.
\end{prop}

We keep the notation of Section~\ref{sec:digits}. Each time we move a
digit from \(U\) to \(Z\), we first multiply the relations by all powers
of \(Z\) that fit below the next digit boundary. The dimensions gained
at the successive steps bound the sum of the degrees in a reduced basis.
At the last step the same count restricts the rank to two consecutive
values. We will turn each possibility into a matrix pencil and count the
marks on its determinantal curves.

Throughout the argument \(e\ge3\) and \(q\ge81\). The auxiliary results
include \(125\) unless explicitly excepted. Suppose \(S\) is a signed
set as in Lemma~\ref{lem:marks}, with \(N=m_q+2\) and \(y_z=z^q\).
We use in particular the bound
\[
   \tau=\frac{q+2\lfloor\sqrt q\rfloor+1}{4}
\]
on the number of agreements \(y_z=g(z)\) with a fractional linear
transformation \(g\) over \(K\).

\subsection{Dimension gained at each digit}

For \(1\le j\le e-1\), put
\[
   b=p^{e-j},\qquad a_j=\frac{p^j+1}{2},\qquad
   m=\frac{b-1}{2},\qquad P_b=b+m .
\]
Write \(C_{i,j}\) for the row \(U^b A_i-B_i\) constructed after
Lemma~\ref{lem:pairs} with the digit split at \(p^j\). Bidegrees here
are in the order \((Z,U)\). The rows have bidegrees at most
\((a_j,P_b)\), and vanish at \((z,z^{p^j})\) for \(z\in S\).
Let \(r_j\) be their rank over \(K(Z)\), and \(H_j\) the sum of
the \(Z\)-degrees of a reduced basis of their \(K[Z]\)-module.
Define
\[
   M_1=\theta,\qquad M_j=\theta p^{j-1}-1\quad(j\ge2),\qquad
   s_j=p^j-1-M_j .
\]
Thus \(a_j\le M_j<p^j\). Denote by \(D_j\) the dimension over \(K\) of
\[
   V_j=\Span_K\{Z^n C_{i,j}: i\in I,\ 0\le n\le M_j-a_j\}.
\]
These shifts preserve the generated \(K[Z]\)-module, since the
unshifted rows are included.

\begin{lemma}\label{higher:shifts}
Every reduced degree is between \(1\) and \(a_j\). We have
\begin{align}
   D_1&=|I|\ge\theta^e,\qquad
          D_1\ge5\cdot 2^{e-2}\quad\text{if }p=3, \label{higher:start}\\
   D_j+H_j&\le (M_j+1)r_j,\qquad D_j\le M_jr_j,\label{higher:height}\\
   D_{j+1}&\ge D_j+s_jr_j\quad(1\le j\le e-2).\label{higher:grow}
\end{align}
In particular, for \(2\le j\le e-1\),
\begin{equation}\label{higher:basic}
    D_j\ge(p-1)\theta^{e+1-j}p^{j-2}.
\end{equation}
\end{lemma}

\begin{proof}
The starting dimension follows from Lemma~\ref{lem:pairs} and the
disjoint \(U\)-supports of \(U^b A_i\) and \(B_i\). A row in the
module that is constant in \(Z\) would have degree at most
\(P_b\le(3q/p-1)/2<N\) in \(U\), with the \(N\) distinct roots
\(z^{p^j}\). It must be zero. Lemma~\ref{lem:rows} now gives the
degree bounds and \eqref{higher:height} by counting through degree
\(M_j\).

For \(1\le j\le e-2\), the shifts of \(V_j\) by
\(1,Z,\ldots,Z^{s_j}\) span a space of dimension at least
\(D_j+s_jr_j\) by Lemma~\ref{lem:rows}.
Every \(Z\)-exponent is still below \(p^j\), so the linear map
\[
    Z^iU^{h+p l}\longmapsto Z^{i+p^j h}V^l
         \qquad(0\le i<p^j,\ 0\le h<p)
\]
is injective there. It replaces the split at \(p^j\) by the one at
\(p^{j+1}\). In fact it sends \(Z^n C_{i,j}\) to \(Z^n C_{i,j+1}\)
in the new variables \(Z,V\), since no shift has carried an exponent
of \(Z\) across the boundary \(p^j\).
The largest shift of an original row is now
\[
   M_j-a_j+s_j=(p^j-3)/2=M_{j+1}-a_{j+1}.
\]
This proves \eqref{higher:grow}. First \(r_1\ge\theta^{e-1}\), whence
\(D_2\ge(p-1)\theta^{e-1}\). After that, \eqref{higher:height}
and \eqref{higher:grow} give
\begin{equation}\label{higher:ratio}
   D_{j+1}\ge\frac{p^j-1}{\theta p^{j-1}-1}D_j
          >\frac p\theta D_j \qquad(2\le j\le e-2).
\end{equation}
Iteration proves \eqref{higher:basic}.
\end{proof}

\subsection{Specialization at a Frobenius power}

An irreducible polynomial is called mixed if it has positive degree
in both variables. A common mixed factor of the rows must divide the
second factor in every pointed row. This imposes a strong condition
on its specializations. We first analyze the rational functions that
arise from these specializations.

\begin{lemma}\label{higher:inverse}
Let \(1\le j\le e\), \(b=p^{e-j}\), and \(u<pb\). If a rational
function \(g\) of degree at most \(u\) satisfies
\[
   g(t^{p^j})=t\qquad(t\in S')
\]
on a subset \(S'\subseteq S\) of size greater than \(u^2+b^2\),
then \(t^q\) is a fractional linear function of \(t\) on \(S'\).
\end{lemma}

\begin{proof}
Write \(g=A/B\) in lowest terms, with \(n=\max(\deg A,\deg B)\).
Set \(w=t^{p^j}\) and let \(\psi\) raise elements of \(K\) to
the \(qb\)-th power. Since \(t^{q^2}=t\), we have
\(\psi(w)=t\) and \(\psi(t)=w^{b^2}\). Write \(P^\psi\) for the
coefficient twist of \(P\), and put
\[
    [P]=\sum_{i=0}^n P_i A^iB^{n-i}\quad
          \text{for }P=\sum_{i=0}^n P_i X^i .
\]
At \(X=w\), the equation \(A(w)=tB(w)\) gives
\([P](w)=B(w)^nP(t)\). Consequently
\begin{equation}\label{higher:composed}
     [A^\psi]=X^{b^2}[B^\psi]
\end{equation}
at every such \(w\), and hence identically since both sides have
degree at most \(n^2+b^2<|S'|\). The factor \([B^\psi]\) is
nonzero at each \(w\), as \(B^\psi(t)=\psi(B(w))\ne0\).
Thus \(b\le n\) and \(\deg[B^\psi]<n^2\).

For each \(t\in S'\) let \(G_t=A-tB\). Its degree is \(n\).
Indeed, if \(A_n=tB_n\), then \(B_n\ne0\) and the coefficient of
degree \(n^2\) in \([B^\psi]\) is \(B_n^n B^\psi(t)\ne0\).
Reducing \eqref{higher:composed} modulo \(G_t\) and using
\(A^\psi(t)=w^{b^2}B^\psi(t)\) gives
\[
   G_t\mid B^n B^\psi(t)(X^{b^2}-w^{b^2}).
\]
Since \(G_t\) is coprime to \(B\), it divides \((X-w)^{b^2}\)
and is a scalar multiple of \((X-w)^n\).
As \(b\le n<pb\) and \(b\) is a power of \(p\),
the leading base-\(p\) digit gives \(\binom nb\ne0\) in \(K\).
Comparing coefficients now gives
\[
   \frac{A_{n-b}-tB_{n-b}}{A_n-tB_n}
      =(-1)^b\binom nb w^b=(-1)^b\binom nb t^q .
\]
The denominator is nonzero on \(S'\), and the transformation is
invertible because the right side takes distinct values at more than
one mark.
\end{proof}

\begin{lemma}\label{higher:pure}
At stage \(j\), let \(u<pb\) satisfy
\begin{equation}\label{higher:size}
   N-u>\max\{\tau,\ u^2+b^2,\ u p^{j-1}+1\}.
\end{equation}
There is no polynomial \(F(Z,U)\) of bidegree \((f,v)\) with
\(0<f<p^j\), \(v\le u\), such that
\[
       F(Z,t^{p^j})\mid (Z-t)^{a_j}\qquad(t\in S).
\]
\end{lemma}

\begin{proof}
Write \(F=\sum_{i=0}^f F_i(U)Z^i\). For at least \(N-u\) marks,
\(F_f(w)\ne0\) at \(w=t^{p^j}\). At these marks the specialization
equals \(F_f(w)(Z-t)^f\). Choose the largest power \(l\) of \(p\)
with \(l\le f\). Again \(\binom fl\) is nonzero in \(K\), so
\[
   t^l=\frac{F_{f-l}(w)}{(-1)^l\binom fl F_f(w)}=\frac{A(w)}{B(w)}
\]
with numerator and denominator of degrees at most \(u\).
For \(l=1\), Lemma~\ref{higher:inverse} contradicts the bound
\(\tau\). For \(l>1\), \(s=p^j/l\) is divisible by \(p\) and at most
\(p^{j-1}\). The polynomial \(A(X^s)-X B(X^s)\) has derivative
\(-B(X^s)\ne0\) and degree at most \(up^{j-1}+1\), yet has all
these distinct \(t^l\) as roots.
\end{proof}

\subsection{Two lower bounds for intermediate ranks}

Fix a stage \(j\). If a mixed factor \(F\) divides all the rows,
its degrees satisfy
\begin{equation}\label{higher:factor-rank}
   \deg_Z F\le a_j,\qquad \deg_U F\le P_b+1-r_j .
\end{equation}
Indeed its multiples of \(U\)-degree at most \(P_b\) span a space
of dimension \(P_b+1-\deg_U F\) over \(K(Z)\).
For every \(t\in S\), the pointed row of Lemma~\ref{lem:pairs}
is \((U-w)^m\) times
\begin{equation}\label{higher:pointed}
      R_t(Z,U)=(U-w)^{m+1} L_t(Z,U)-(Z-t)^{a_j},
      \qquad w=t^{p^j}.
\end{equation}
Here \(L_t(t,w)=0\), and \(R_t\) is itself a relation at the marks.
The mixed factor must divide \(R_t\), so its specialization at \(w\)
divides \((Z-t)^{a_j}\).

\begin{lemma}\label{higher:intersection}
Suppose \(r_j\ge2\) and \(u=P_b+1-r_j\) satisfies
\eqref{higher:size}. Then \(N\le P_b H_j\).
\end{lemma}

\begin{proof}
Since \(u<pb\), Lemma~\ref{higher:pure} excludes a common mixed
factor. Let \(c,h\) be the smallest and largest reduced degrees.
Factor a reduced row of degree \(c\). For each of its mixed factors
of bidegree \((f,v)\), choose a basis row not divisible by that
factor. By Lemma~\ref{lem:bezout}, the factor contains at most
\(fP_b+vh\) marks. This bound also holds for a factor in just one
variable, which contains at most one mark. Summing gives
\(N\le P_b(c+h)\le P_b H_j\), since we can take the two extreme
degrees from distinct rows.
\end{proof}

\begin{lemma}\label{higher:graph}
Suppose \(H_j<2r_j\), all reduced degrees are at most \(h\), and
\[
    (h+1)P_b<N,\qquad a_j\le m+1,\qquad 2u<N,
    \qquad u=P_b+1-r_j .
\]
Then \(t=g_1(t^{p^{j+1}})\) for all \(t\in S\), with \(g_1\)
rational of degree at most \(\lfloor u/p\rfloor\).
\end{lemma}

\begin{proof}
Some reduced row has \(Z\)-degree one. Remove its content in \(K[U]\)
to obtain \(B(U)Z-A(U)\) with coprime \(A,B\). This irreducible
factor has \(U\)-degree \(v=\max(\deg A,\deg B)\). The removed
content accounts for at most \(P_b-v\) marks, so the factor contains at
least \(N-P_b+v>1\) marks. Thus \(v>0\). Every basis row is divisible
by this factor, since otherwise Lemma~\ref{lem:bezout} bounds the
number of its marks by
\[
     P_b+hv\le hP_b+v<N-P_b+v .
\]
Hence \(v\le u\) by \eqref{higher:factor-rank}.

Substitute \(Z=A/B\) in \eqref{higher:pointed} and clear denominators.
This gives the polynomial identity
\[
   (A-tB)^{a_j}=(U-w)^{m+1} B^{a_j} L_t(A/B,U).
\]
The product \(B^{a_j}L_t(A/B,U)\) is polynomial because the
\(Z\)-degree of \(L_t\) is at most \(a_j\). First
\(A(w)=tB(w)\), so \(B(w)\ne0\) by coprimality. Then the product
vanishes at \(w\) since \(L_t(t,w)=0\). As \(m+2>a_j\), the root
\(w\) of \(A-tB\) has multiplicity at least two. It follows that
\(A'B-AB'\) vanishes at the \(N\) distinct values \(w\), hence
identically by \(2u<N\). Coprimality gives \(A\mid A'\) and
\(B\mid B'\), forcing both derivatives to vanish. Thus
\(A/B=g_1(U^p)\) with the asserted degree bound.
\end{proof}

\begin{lemma}\label{higher:small-ranks}
We have \(r_2\ge5\) for \(q=81\), \(r_1\ge17\) for \(q=343\),
and \(r_{e-2}\ge9\) for \(p=5,\ e\ge4\).
\end{lemma}

\begin{proof}
First take the three cases in the following table. Here \(D_*\)
is a lower bound for \(D_j\) from \eqref{higher:start}--\eqref{higher:basic},
and \(r_*=\lceil D_*/M_j\rceil\). If \(r_j=r_*\), then by
\eqref{higher:height} the total degree is at most
\(H_*=(M_j+1)r_*-D_*\), and each degree is at most
\(h=H_*-r_*+1\). Put \(u=P_b+1-r_*\).
\[
\begin{array}{c|rr|rrrr|rrr}
 q & j & N & M_j & D_* & r_* & H_* & h & P_b & u\\
 \hline
 81  & 2 & 43  & 5  & 20  & 4  & 4  & 1 & 13 & 10\\
 343 & 1 & 175 & 4  & 64  & 16 & 16 & 1 & 73 & 58\\
 625 & 2 & 315 & 14 & 108 & 8  & 12 & 5 & 37 & 30
\end{array}
\]
In each row \(b=p^2\), \(a_j\le m+1\), and the hypotheses of
Lemma~\ref{higher:graph} hold. Its degree bounds are \(3,8,6\)
respectively. With \(j+1\) in place of \(j\), the corresponding
values of \(u^2+b^2\) in Lemma~\ref{higher:inverse} are
\(18,113,61\), all less than \(N\). Each degree bound is below
\(p^2\). We get fractional linear agreement at all \(N>\tau\)
marks, proving \(r_j>r_*\).

Now let \(p=5,\ e\ge5,\ j=e-2\). We have \(P_b=37\) and
\[
  D_j\ge108\cdot5^{e-4},\qquad M_j+1=15\cdot5^{e-4},
\]
so \(r_j\ge8\). If \(r_j=8\), use \(u=30\) in
Lemma~\ref{higher:intersection}. Indeed
\[
    30^2+25^2+30=1555<q/2,\qquad
    30\cdot5^{j-1}+31=30q/125+31<q/2 .
\]
Also \(\tau+30<q/2\) since \(q\ge3125\).
It follows that \(N\le37H_j\).
For \(e=5\), \(D_2\ge324\) gives \(r_2\ge24\), then
\(D_3\ge324+10\cdot24=564\). Thus \(H_3\le8\cdot75-564=36\)
and \(37H_3\le1332<q/2\). For \(e\ge6\), keep the first two ratios
in \eqref{higher:ratio} before using \(5/3\) thereafter. This gives
\[
    D_j\ge4\cdot3^{e-1}\frac{24}{14}\frac{124}{74}
              \left(\frac53\right)^{e-6}\ge2792\cdot5^{e-6}.
\]
Hence \(H_j\le(8\cdot375-2792)5^{e-6}=208\cdot5^{e-6}\).
Again \(37H_j<q/2\) since \(2\cdot37\cdot208<5^6\).
\end{proof}

\subsection{The sum of degrees at the last stage}

From now on put
\[
  Q=p^{e-1},\qquad x=\theta/p,\qquad L=M_{e-1}+1=xQ,\qquad
  (D,r,H)=(D_{e-1},r_{e-1},H_{e-1}).
\]
The critical quantity is the deficit of \(D\) from \(\theta L\).
We bound it by \(H_0\), so that \eqref{higher:height} gives
\(H\le H_0+(r-\theta)L\).

\begin{lemma}\label{higher:budget}
There is an \(H_0\ge0\) such that
\begin{align}
  D+H_0&\ge\theta L,\qquad H_0<Q/2,\qquad H_0+L<Q,
      \label{higher:deficit}\\
  H_0+2L+(\theta-2)Q&<N.\label{higher:rank-test}
\end{align}
For \(q\ne125\) we also have
\begin{equation}\label{higher:total-test}
      3H_0\le Q,\qquad \theta(H_0+L)<N .
\end{equation}
One can take \(H_0=1\) at \(81\) and \(H_0=14\) at \(343\).
\end{lemma}

\begin{proof}
For \(p\ge11\), put \(H_0=x^2Q\).
Equation~\eqref{higher:basic} gives \(D\ge(p-1)x^2Q=\theta L-H_0\).
Since \(x\le6/11\), we have
\[
    3x^2<1,\qquad x^2+2x<3/2,\qquad x^2(1+x)<1/2 .
\]
These give the remaining bounds using \(N>pQ/2\) and
\(p/2=\theta-1/2\).

For \(p=3,5,7\) the table gives the choices and the two quantities
\[
     B_1=H_0+2L+(\theta-2)Q,\qquad B_2=\theta(H_0+L)
\]
to be compared with \(N\). All columns after \(s\) are divided by
the scale \(s\). The entry \(D_*/s\) means that \(D\ge D_*\).
\[
\begin{array}{cc|c|rrr|rrr}
  p&e&s& Q/s & L/s & D_*/s & H_0/s & B_1/s & B_2/s\\
  \hline
 3 &4    &1       &27  &18  &35  &1   &37   &38\\
 3 &5    &1       &81  &54  &100 &8   &116  &124\\
 3 &\ge6 &3^{e-6} &243 &162 &308 &16  &340  &356\\
 5 &3    &1       &25  &15  &36  &9   &64   &72\\
 5 &\ge4 &5^{e-4} &125 &75  &198 &27  &302  &306\\
 7 &3    &1       &49  &28  &98  &14  &168  &168\\
 7 &\ge4 &7^{e-4} &343 &196 &682 &102 &1180 &1192
\end{array}
\]
Here \(D_*+H_0=\theta L\) in all rows. For the strict bounds,
\(N>pQ/2\) suffices except that we use \(N=125\) at \(q=243\)
and \(N=65\) at \(q=125\). At \(125\) we need only \(B_1<N\),
as \eqref{higher:total-test} is reserved for the other cases.

To verify the column for \(D\), take \(p=3\) first. Then
\(D_2\ge5\cdot2^{e-2}\). At \(e=4\), Lemma~\ref{higher:small-ranks}
gives \(D_3\ge20+3\cdot5=35\). At \(e=5\) the successive bounds are
\[
   D_2\ge40,\quad r_2\ge8,\quad D_3\ge64,\quad
   r_3\ge4,\quad D_4\ge100 .
\]
For \(e\ge6\), using \(8/5\) in the first step of
\eqref{higher:ratio} gives
\[
     D_{e-3}\ge5\cdot2^{e-2}\frac85
         \left(\frac32\right)^{e-6}=128s .
\]
Now \(M_{e-3}+1=18s\) gives \(r_{e-3}\ge8\), so
\(D_{e-2}\ge(128+9\cdot8)s=200s\). As \(M_{e-2}+1=54s\), we have
\(r_{e-2}\ge4\), hence \(D\ge(200+27\cdot4)s=308s\).

For \(p=5,\ e=3\), use \(D_2\ge27+r_1\ge36\).
For \(e\ge4\), \eqref{higher:basic} and Lemma~\ref{higher:small-ranks}
give \(D_{e-2}\ge108s\) and \(r_{e-2}\ge9\). Thus
\(D\ge(108+10\cdot9)s\).

Finally, for \(p=7,\ e=3\) we have \(D_2\ge64+2\cdot17=98\).
For \(e\ge4\) the first step of \eqref{higher:ratio} gives
\[
     D\ge6\cdot4^{e-1}\frac{48}{27}
           \left(\frac74\right)^{e-4}\ge682s .
\]
This proves the table.
\end{proof}

\subsection{The last shift and the matrix pencil}

Use \(T\) for the last variable \(U\), and set
\(\nu(T)=(1,T,\ldots,T^\beta)^{\mathsf t}\).
The only available exponents of \(T\) are \(0,\ldots,\beta\) and
\(p,\ldots,p+\beta\), also after taking \(K[Z]\)-linear combinations.
Thus a reduced basis at the last stage is the column of polynomials
\[
      (T^p A-B)\nu(T)
\]
for two \(r\)-by-\(\theta\) matrices \(A,B\) over \(K[Z]\).
The rows of \([A\ B]\) are independent over \(K(Z)\). The sum of
their degrees is \(H\), and the pencil
\(P(Z,Y)=B(Z)-YA(Z)\) satisfies
\begin{equation}\label{higher:marked}
      P(z,y_z)\nu(z^Q)=0\qquad(z\in S).
\end{equation}

\begin{lemma}\label{higher:columns}
We have
\[
     (2\theta-1)Q<N+D+(Q-L)r\le2\theta Q .
\]
The matrix \(A\) has full column rank over \(K(Z)\), and
\[
   r=\theta+k,\qquad k\in\{0,1\},\qquad H\le H_0+kL<Q .
\]
\end{lemma}

\begin{proof}
Since \(H_0<Q/2<L\), \eqref{higher:deficit} gives
\(D>(\theta-1)L\). Thus \(r\ge\theta\) by \eqref{higher:height}, and
\[
    N+D+(Q-L)r\ge N+\theta Q-H_0>(2\theta-1)Q .
\]
Shift \(V_{e-1}\) through \(Q-L\) further powers of \(Z\), gaining
at least \((Q-L)r\) dimensions. All \(Z\)-degrees are still less
than \(Q\), so \(T=Z^Q\) gives an injective substitution. The
resulting polynomials vanish on \(S\) and have the form
\[
       Z^q A_*(Z)-B_*(Z),\qquad \deg A_*,\deg B_*<\theta Q .
\]
Keep the coefficients of \(A_*\) and those of \(B_*\) of index at
least \(N\). These determine the polynomial, since their common kernel
consists of polynomials of degree below \(N\) vanishing on \(S\).
As \(N\le(q+7)/2\le\theta Q\), the number of retained coefficients
is \(2\theta Q-N\). This proves the upper bound. If
\(r\ge\theta+2\), then
\[
    N+D+(Q-L)r
       \ge N+\theta Q-H_0+2(Q-L)>2\theta Q
\]
by \eqref{higher:rank-test}. This gives the stated range of ranks,
and the height follows from \eqref{higher:height} and
\eqref{higher:deficit}.

If the columns of \(A\) were dependent, every shifted row would
satisfy the same dependence among its upper coefficients. In
\(A_*=\sum_{i=0}^{\beta} Z^{iQ}a_i(Z)\), with \(\deg a_i<Q\),
this would determine one \(a_i\) from the others over \(K(Z)\).
Omitting its \(Q\) coefficients would give
\(N+D+(Q-L)r\le(2\theta-1)Q\), contrary to the strict lower bound.
\end{proof}

The next lemma separates the counting argument from the estimates for
individual curves. For the rectangular pencil the maximal minors may
vanish simultaneously at isolated marks as well as along common
components. The coefficients of a primitive left kernel vector control
those isolated marks.

\begin{lemma}\label{higher:pencil}
Suppose \(P=B-YA\) is an \((\theta+k)\)-by-\(\theta\) pencil as
above, with \(k=0\) or \(1\), \(A\) of full column rank,
\([A\ B]\) of full row rank, and the sum of row degrees of
\([A\ B]\) at most \(H\). Assume each \(P(z,y_z)\) has a nonzero
right kernel vector \(w_z\). Let \(G\) be the gcd in \(K[Z,Y]\) of
the maximal minors of \(P\). It is nonzero and has bidegree
\((u_0,v_0)\) with
\[
    u_0\le H,\qquad v_0\le\theta-k .
\]
For every mixed factor \(F\) of \(G\) there is a column \(h\) of
polynomials of bidegrees at most \((H,\theta-1)\) such that
\(Ph\equiv0\pmod F\) and \(h\not\equiv0\pmod F\).

If \(k=0\), all the marks lie on \(G=0\).
If \(k=1\), write the row of signed maximal minors as \(G\lambda\)
and put \(\ell=\deg_Y\lambda\), the largest degree among its entries.
Then \(1\le\ell\le\theta-v_0\) and
\[
      \lambda P=0,\qquad
      \lambda A=\sum_{i=0}^{\ell-1} c_i(Z)Y^i .
\]
The \(c_i\) are independent over \(K(Z)\), of degrees at most
\(H-u_0\), with \(c_i(z)w_z=0\) for every mark. At marks outside
\(G=0\) the vector \((\lambda A)(z,y_z)\) vanishes, and there are
at most \(\ell(H-u_0)\) such marks.

In particular, let \(C\ge1\). If each mixed factor of \(G\) of
bidegree \((u,v)\) contains at most \(u+Cv\) marks, then
\begin{equation}\label{higher:pencil-count}
  N\le
  \begin{cases}
       H+C\theta & (k=0),\\
       \max\{\theta H,\ H+C(\theta-1)\} & (k=1).
  \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Some maximal minor has nonzero leading coefficient in degree
\(\theta\) in \(Y\), by the column rank of \(A\). Each maximal minor
has \(Z\)-degree at most \(H\) by expansion. For a mixed factor \(F\)
of \(G\), work over the fraction field of \(K[Z,Y]/(F)\).
The rank \(\rho\) of \(P\) there is less than \(\theta\).
Choose a nonzero minor of size \(\rho\), append one more column on
the same rows, and take the signed minors of size \(\rho\).
Extending by zero in the other columns gives a right kernel vector,
since the chosen rows span the row space. Its entries can be taken
as the corresponding polynomial minors, of bidegrees at most
\((H,\rho)\). At rank zero we may use a coordinate vector.

Every maximal minor vanishes at every mark. This gives the assertion
for \(k=0\). For \(k=1\), order the signed minors by the deleted row.
Cofactor expansion gives \(\lambda P=0\), and \(v_0+\ell\le\theta\).
The left kernel over \(K(Z,Y)\) is one-dimensional, and every
polynomial vector in it is a polynomial multiple of \(\lambda\).
Indeed the entries of \(\lambda\) have gcd one, so a denominator
in a reduced scalar multiple would have to be a unit. Clearing
denominators in \(Z\), we see that \(\ell\) is the least \(Y\)-degree
of a nonzero left kernel vector over \(K(Z)[Y]\). Also \(\ell>0\),
since a constant vector in \(Y\) would annihilate both \(A\) and \(B\).

Write \(\lambda=\sum_{i=0}^{\ell}\lambda_iY^i\). Comparing coefficients
in \(\lambda B=Y\lambda A\) gives
\[
     \lambda_\ell A=0,\qquad
     \lambda_i A=\lambda_{i+1}B=c_i \quad(0\le i<\ell).
\]
The polynomial rows
\[
      T_i(Y)=\sum_{j=i+1}^{\ell}\lambda_jY^{j-i-1}
      \qquad(0\le i<\ell)
\]
satisfy \(T_iP=c_i\). They are independent over \(K(Z)\) by their
distinct degrees and common nonzero leading row \(\lambda_\ell\).
A dependence among the \(c_i\) would therefore produce a nonzero
left kernel vector of degree less than \(\ell\). Each entry of
\(G\lambda A\) is the determinant obtained by adjoining the
corresponding column of \(A\) to \(P\), up to sign. This bounds its
\(Z\)-degree by \(H\), so \(\deg c_i\le H-u_0\).

At any mark, multiply \(\lambda(z,Y)P(z,Y)=0\) by \(w_z\). We get
\[
     (y_z-Y)(\lambda A)(z,Y)w_z=0,
\]
which proves \(c_i(z)w_z=0\) for all \(i\). If \(G(z,y_z)\ne0\),
all entries of \(\lambda(z,y_z)\) vanish. Thus
\(\sum_i y_z^i c_i(z)=0\), a nontrivial dependence.
A nonzero minor of order \(\ell\) of the matrix with rows \(c_i\)
has degree at most \(\ell(H-u_0)\) and vanishes at all these distinct
\(z\). This proves the count outside \(G=0\).

An irreducible factor in one variable contains at most one mark.
Hence under the hypothesis on mixed factors, at most \(u_0+Cv_0\)
marks lie on \(G=0\), by summing over factors. For \(k=1\) the total
is at most
\[
    u_0+Cv_0+\ell(H-u_0)\le\ell H+C(\theta-\ell).
\]
Taking the maximum at \(\ell=1,\theta\) proves
\eqref{higher:pencil-count}.
\end{proof}

\subsection{Mixed factors and marked fibers}

The two cases for a mixed factor \(F(Z,Y)\) require different uses
of the pointed rows. When \(F_Z=0\), we can take \(p\)-th roots
and use the specialization argument. When \(F_Z\ne0\), we count
roots of an auxiliary polynomial over the fibers \(Y=y_t\), allowing
multiple roots of \(F(Z,y_t)\).

\begin{lemma}\label{higher:inseparable}
Let \(F(Z,Y)\) be mixed and irreducible, of bidegree \((u,v)\)
with \(v\le\theta\) and \(F_Z=0\). Then \(F\) contains at most
\(u+a_*v\) marks, where \(a_*=(Q+1)/2\).
\end{lemma}

\begin{proof}
Every exponent of \(Z\) in \(F\) is divisible by \(p\), so write
\[
       F(Z,T^p)=\widetilde F(Z,T)^p .
\]
Here \(\widetilde F\) has bidegree \((u/p,v)\) and is irreducible.
Indeed the map \(\sum_i D_i(Z)T^i\mapsto\sum_i D_i(Z)^pY^i\)
takes \(\widetilde F\) to \(F\) and preserves products and nonconstant
polynomials. At each mark of \(F\) we have \(\widetilde F(z,z^Q)=0\).

Suppose there are more than \(u+a_*v\) such marks. Then \(u<N\le q\),
so \(0<u/p<Q\). At stage \(e-1\) every \(R_t\) in
\eqref{higher:pointed} has bidegree at most \((a_*,p)\) and vanishes
at all \((z,z^Q)\). Thus \(\widetilde F\mid R_t\) by Lemma~\ref{lem:bezout},
since the intersection bound is \(p(u/p)+a_*v\).
In particular \(\widetilde F(Z,t^Q)\mid(Z-t)^{a_*}\) at every \(t\).

This contradicts Lemma~\ref{higher:pure} with \(j=e-1,\ b=p\)
and degree bound \(\theta\). To check \eqref{higher:size}, first
\(\tau+\theta<q/2\) since \(\sqrt q\le q/9\) and
\(\theta\le p\le q/9\). Also \(\theta^2+p^2+\theta<q/2\),
directly for \(p=3\), and by \(2p^2+p<p^3/2\) for \(p\ge5\).
Finally \(\theta p^{e-2}+1+\theta\le Q+1+p<pQ/2\), since
\(Q\ge p^2\).
\end{proof}

\goodbreak
\begin{lemma}\label{higher:kernel}
Let \(F(Z,Y)\) be mixed and irreducible of bidegree \((u,v)\),
with \(F_Z\ne0\). Suppose \(h=(h_i)_{0\le i\le\beta}\) is a column
of polynomials in \(Z,Y\) of bidegrees at most \((H',a')\), not
all divisible by \(F\). Let \(\delta=0\) or \(1\). Suppose that
for each \(t\in S\), at every root \(\xi\) of \(F(Z,y_t)\),
\begin{equation}\label{higher:pairing}
    \sum_{i=0}^\beta \binom{\beta}{i}(-t^Q)^{\beta-i}
                         h_i(\xi,y_t)=0 ,
\end{equation}
where for \(\delta=1\) we allow the exception \(\xi=t\). Then
\begin{equation}\label{higher:kernel-bound}
     uN\le\delta N+pH'v+(3v+pa'+\beta)u .
\end{equation}
For the last-stage pencil, \(Ph\equiv0\pmod F\) implies
\eqref{higher:pairing} with \(\delta=1\).
\end{lemma}

\begin{proof}
For the last assertion, expand the pointed row
\((T-t^Q)^\beta R_t\) as
\[
      (T^p-y_t)L_t-(Z-t)^{a_*}(T-t^Q)^\beta .
\]
Passing from \(T^pA-B\) to \(B-YA\), its coefficient row becomes
that of
\[
      (y_t-Y)L_t+(Z-t)^{a_*}(T-t^Q)^\beta
\]
in the powers \(T^i\), \(0\le i\le\beta\). This row is in the
\(K[Z]\)-span of the rows of \(P\). At \((\xi,y_t)\) with
\(F(\xi,y_t)=0\) and \(\xi\ne t\), pairing with \(h\) and
cancelling \((\xi-t)^{a_*}\) gives \eqref{higher:pairing}.

For the bound, set
\[
      J=\sum_{i=0}^{\beta}
           \binom{\beta}{i}^{p}(-Y)^{\beta-i} h_i^p .
\]
The bidegree is at most \((pH',pa'+\beta)\). We claim \(F\nmid J\).
Indeed for any \(W\) with \(W_Z=0\), if \(W=F B\) then
\(F\mid F_ZB\), hence \(F\mid B\), as \(F_Z\ne0\) has smaller
\(Z\)-degree than \(F\). Thus \(F^2\mid W\) and \(F\mid YW_Y\).
Since \(J_Z=0\), if \(F\mid J\) then
\(F\mid(Y\partial_Y)^jJ\) for every \(j\ge0\).
The summands of \(J\) have distinct eigenvalues
\(\beta-i\) for \(Y\partial_Y\), since \(\beta<p\).
Vandermonde inversion would give divisibility of every summand
by \(F\). This is impossible since \(F\nmid Y\), all binomial
coefficients are nonzero, and some \(h_i\) is nonzero modulo \(F\).

The resultant \(\mathcal R=\operatorname{Res}_Z(F,F_ZJ)\) is nonzero
since \(F\) is irreducible of positive \(Z\)-degree and divides
neither \(F_Z\) nor \(J\). By its Sylvester determinant,
\[
   \deg_Y\mathcal R
   \le (u-1+pH')v+u(v+pa'+\beta).
\]
For at least \(N-v\) distinct values \(y_t\), the leading
\(Z\)-coefficient of \(F\) stays nonzero. In each such fiber a
root of multiplicity \(m'\) contributes at least \(m'-1\)
copies to \(F_Z(Z,y_t)\). Equation~\eqref{higher:pairing} raised
to the \(p\)-th power supplies a zero of \(J\) for the remaining
copy, with at most \(\delta\) exceptions in the whole fiber.
Thus the specialized \(F\) and \(F_Z J\) have a common divisor
of degree at least \(u-\delta\).

The specialized Sylvester matrix consequently has nullity at least
\(u-\delta\), even if the second polynomial drops in degree.
Indeed the image of the Sylvester map consists of multiples of the
common divisor in the space of polynomials of degree less than the
matrix size. By constant row operations at least \(u-\delta\) rows
can be made zero at \(Y=y_t\), so \((Y-y_t)^{u-\delta}\mid\mathcal R\).
We conclude that \((N-v)(u-\delta)\le\deg_Y\mathcal R\).
Combining the two bounds and discarding the saving
\((1+\delta)v\) gives \eqref{higher:kernel-bound}.
\end{proof}

\subsection{Counting the marks on the factors}

\begin{proof}[Proof of Proposition~\ref{prop:higher}]
Assume now \(q\ne125\). Use the pencil of \eqref{higher:marked},
with \(r=\theta+k\) as in Lemma~\ref{higher:columns}. We will bound
the number of marks on each mixed factor of \(G\) in
Lemma~\ref{higher:pencil} by \(u+Cv\), where \((u,v)\) is its
bidegree and
\[
 C=
 \begin{cases}
    19 & q=81,\\
    40 & q=343,\\
    \max\{a_*,17\theta,2\lfloor\sqrt q\rfloor+2\theta+10\}
       & \text{otherwise}.
 \end{cases}
\]
In all cases \(C\ge a_*\). The two numerical bounds needed are
\begin{equation}\label{higher:cost}
       H_0+\theta C<N,\qquad 4(3\theta+p\beta+\beta)\le N .
\end{equation}
At \(81\) the left sides are \(39,40\) with \(N=43\), and at
\(343\) they are \(174,144\) with \(N=175\).

In the other cases we can replace \(H_0\) by \(Q/3\) and compare
with \(q/2\). For the term \(a_*\) we have
\[
    \frac{Q/3+\theta a_*}{q}
       =\frac1{3p}+\frac{x}{2}\left(1+\frac1Q\right)
       \le\frac{13}{27}<\frac12 .
\]
It remains to bound
\[
  X_1=Q/3+17\theta^2,\quad
  X_2=Q/3+\theta(2\sqrt q+2\theta+10),\quad
  X_3=12\theta+2(p^2-1).
\]
Each \(X_i/q\) decreases with \(q\) for fixed \(p\).
At \(q=p^3\) they also decrease with \(p\), as is seen by writing
\(\theta=xp\), with \(x=(1+1/p)/2\), and
\(X_3=2p^2+6p+4\).
Thus the following upper bounds suffice. For \(X_2\) we use
\(\sqrt{243}<16\) and \(\sqrt{1331}<37\).
\[
   \begin{array}{cc|rrr}
       p&q&X_1&X_2&X_3\\
       \hline
       3 &243  &95 &119 &40\\
       5 &625  &195&240 &84\\
       7 &2401 &387&579 &144\\
       11&1331 &653&617 &312
   \end{array}
\]
The bounds for all three \(X_i\) are below \(q/2\), proving
\eqref{higher:cost}.

Consider a mixed irreducible factor \(F\) of \(G\), so that
\(1\le v\le\theta-k\). If \(F_Z=0\), Lemma~\ref{higher:inseparable}
gives the required bound. Otherwise use the kernel vector of
Lemma~\ref{higher:pencil} in Lemma~\ref{higher:kernel}, with
\(H'=H,\ a'=\beta,\ \delta=1\). We get
\[
    (N-3v-p\beta-\beta)u\le N+pHv .
\]
By \eqref{higher:cost} the coefficient of \(u\) is at least \(3N/4\).
Also \(pH<pQ=q<2N\) by Lemma~\ref{higher:columns}. Hence \(u\le4v\),
as \(N+2Nv\le3Nv\).

For \(u\ne v\), interchanging the variables and raising all
coefficients of \(F\) to the \(q\)-th power gives a distinct
irreducible curve through the same marks, since \(y_z^q=z\).
Lemma~\ref{lem:bezout} bounds their number by \(u^2+v^2\).
Outside \(81,343\) this is at most \(17v^2\le Cv\).
For \(u=v=1\), irreducibility makes the equation a fractional
linear relation. Lemma~\ref{lem:marks} gives at most \(C+1\)
agreements in every case. For \(u=v\ge2\), outside \(81,343\),
Lemma~\ref{lem:contact} gives at most \(Cv\) marks.

At \(81\), if \(v=2\) then \(k=0\), so \(H\le1\) and the kernel
bound gives \(33u\le49\). Hence \(u\le1\) in this case.
For \(v=1\) we already have \(u\le4\). In either case the unequal
degrees satisfy \(u^2+v^2\le u+19v\).

At \(343\) we have \(H\le14+28=42\), so
\[
      139u\le(151-3v)u\le175+294v<139(3v+1).
\]
Consequently \(u\le3v\), and \(u^2+v^2\le10v^2\le40v\) when
\(u\ne v\). For \(u=v=2,3,4\), the bounds \(77,122,161\) from
Lemma~\ref{lem:contact} are each at most \(41v=u+40v\).

This proves the factor estimate. If \(k=0\), then
\eqref{higher:pencil-count} gives \(N\le H_0+\theta C<N\).
If \(k=1\), it gives \(N\le\max\{\theta H,\theta C\}\).
But \(\theta H\le\theta(H_0+L)<N\) by
\eqref{higher:total-test}, and \(\theta C<N\) by
\eqref{higher:cost}. Both possible ranks are excluded.
\end{proof}

\section{The cubic parameter \texorpdfstring{\(q=125\)}{q=125}}\label{sec:cubic}

\begin{prop}\label{cubic:exclusion}
For \(q=125\) there is no signed set of marks satisfying the
conclusions of Lemma~\ref{lem:marks}.
\end{prop}

Suppose such a set \(S\) exists. We have \(d=63\), \(N=65\), and
at most \(20\) marks satisfy any one fractional linear relation
between \(z\) and \(y_z\).
Write
\[
     V_z=z^5,\qquad T_z=z^{25},\qquad y_z=z^{125}.
\]
We use \(Z,V,T,Y\) as independent variables, specifying when a power
is substituted for one of them. The key point is that sufficiently
many relations linear in \(Z\) at the first stage yield a relation
of degree at most two in \(T\) at the last stage. This will rule out
three independent coefficient vectors in the final pencil.

\subsection{The two stages}

In the notation of Section~\ref{sec:higher}, \(Q=25\), \(\theta=3\)
and \(\beta=2\). The base-five digits of \(63\), starting with the
units digit, are \(3,2,2\). Lemma~\ref{lem:pairs} gives \(27\) independent pairs
\((A_i,B_i)\), written here as polynomials of degrees at most
\((3,2,2)\) in \((Z,V,T)\). Start with the rows
\[
                    T^5 A_i-B_i .
\]
At the first stage set \(T=V^5\), and at the second set \(V=Z^5\)
in the original rows. Thus the two stages have degree bounds
\((3,37)\) in \((Z,V)\) and \((13,7)\) in \((Z,T)\), respectively.
Each stage gives a module over \(K[Z]\). Every row vanishes at the
corresponding marks, so a row independent of \(Z\) must be zero.

Let \(\rho=r_1\), \(r=r_2\) be the two ranks and let \(H=H_2\) be
the sum of the reduced row degrees at the second stage. Denote by
\(n\) the number of first-stage reduced rows of degree one in \(Z\).
By Lemma~\ref{lem:rows}, these rows contribute three dimensions
each through degree three, and each other reduced row contributes
at most two. Hence
\begin{equation}\label{cubic:first}
             27\le 2\rho+n,\qquad \rho\ge 9 .
\end{equation}
Shifting once at the first stage and then merging the next digit gives
\(D_2\ge 27+\rho\) dimensions through degree \(14\). The bounds of
Lemmas~\ref{higher:shifts} and~\ref{higher:columns} read
\[
       D_2\le 14r,\qquad D_2+10r\le 150-65,\qquad H+D_2\le 15r .
\]
In particular
\begin{equation}\label{cubic:budget}
     r\in\{3,4\},\qquad H\le 15r-27-\rho\le 15r-36<9(r-1).
\end{equation}
Write the reduced rows at the second stage as the entries of
\[
      (T^5 A-B)\nu(T),\qquad
      \nu(T)=(1,T,T^2)^{\mathsf t},
\]
where \(A,B\) are \(r\)-by-\(3\) matrices over \(K[Z]\). This is
possible since only the powers \(0,1,2,5,6,7\) of \(T\) occur.
The rows of \([A\ B]\) are independent over \(K(Z)\), and \(A\) has
full column rank by Lemma~\ref{higher:columns}, since
\(65+D_2+10r\ge 131>125\).

\subsection{The degree-seven obstruction}

An irreducible curve in \(Z,Y\) of bidegree \((u,v)\) with \(u\ne v\)
contains at most \(u^2+v^2\) marks. Indeed,
interchanging its variables and raising its coefficients to the
\(125\)-th power gives a distinct irreducible curve through the
same marks, since \(z^{125^2}=z\). Apply Lemma~\ref{lem:bezout}.
An irreducible polynomial of bidegree \((1,1)\) defines a fractional
linear relation and thus contains at most \(20\) marks.

\begin{lemma}\label{cubic:graphs}
A nonzero polynomial of bidegree at most \((6,1)\) has at most
\(52\) marked zeros in \((Z,Y)\), and at most \(61\) in
\((T,Z)\). No nonzero polynomial of bidegree at most \((7,1)\)
in \((T,Z)\) vanishes at all \(65\) marks.
\end{lemma}

\begin{proof}
In either pair of variables, a polynomial independent of the second
variable has at most as many marked zeros as its degree. Otherwise
divide out the common factor of the two coefficients in the first
variable. If the original degree bound in that variable is \(a\)
and the resulting graph has degree \(s\), this removes at most
\(a-s\) marks. The reduced equation is irreducible, and its
denominator cannot vanish on the graph at a finite point.

For \(Y=g(Z)\) the graph contains at most
\(\max\{20,1+s^2\}\) marks by the preceding bounds. For \(0\le s\le6\)
we need only \(6-s+\max\{20,1+s^2\}\le52\).
For \(Z=g(T)\) with \(s\le6\), use Lemma~\ref{higher:inverse} with
\(b=5\). More than \(25+s^2\) agreements would give a fractional
linear relation on those marks, which is impossible. This also
holds for a constant graph, which contains at most one mark. Hence
\[
     6-s+25+s^2\le 61,\qquad 7-s+25+s^2\le 62
     \qquad(0\le s\le 6).
\]

There remains the possibility of a graph of degree seven through
all the marks. By~\eqref{cubic:budget}, at least two second-stage
reduced rows have \(Z\)-degree at most eight, since \(r-1\) rows
of degree at least nine would give \(H\ge9(r-1)\). The graph
divides each of these two rows, since otherwise its intersection
with the row would have at most
\(7\cdot 8+7=63\) points by Lemma~\ref{lem:bezout}. The graph
already has \(T\)-degree seven, so both rows are multiples of its
equation by polynomials in \(Z\) alone. This contradicts their
independence over \(K(Z)\).
\end{proof}

\subsection{Two columns at the first stage}

Put \(\mathcal D=\{a+5b:0\le a,b\le2\}\), with \(a,b\) integers.
The \(V\)-exponents of every first-stage row lie in
\(\mathcal D\cup(25+\mathcal D)\). In the \(n\) rows linear in \(Z\),
replace each \(V^{25+k}\), \(k\in\mathcal D\), by \(YV^k\). The
coefficient pairs of \(1,Z\) span an \(n\)-dimensional space
\(\mathcal W\) over \(K\). Write its elements as
\[
  w=w_0(V)+Yw_1(V)\in K[V,Y]^2,\qquad w^*=w(V,V^{25}).
\]
Here the entries of \(w_0,w_1\) have support in \(\mathcal D\).
The substitution \(w\mapsto w^*\) is injective, and
\begin{equation}\label{cubic:marks}
                  w^*(V_z)(1,z)^{\mathsf t}=0
                  \qquad (w\in\mathcal W,\ z\in S).
\end{equation}

\begin{lemma}\label{cubic:two}
If \(n\ge5\), some two rows \(u^*,v^*\), with \(u,v\in\mathcal W\),
are independent over \(K(V)\).
\end{lemma}

\begin{proof}
Suppose all their two-row determinants vanish. The determinants
before substituting \(Y=V^{25}\) have \(V\)-degree at most \(24\),
so they also vanish identically. In particular all \(w_1\) are
proportional over \(K(V)\). The map \(w\mapsto w_1\) is injective.
Indeed, if \(w_1=0\), then \(w_0(Z^5)(1,Z)^{\mathsf t}\) has degree
at most \(61\) and vanishes on \(S\). Its two summands use disjoint
residue classes of exponents modulo five, so \(w_0=0\).

Choose a coordinate of \(w_1\) of maximal degree for one nonzero
row. By proportionality the same coordinate has maximal degree
for every nonzero row. Its only possible exponents above six are
\(7,10,11,12\). Imposing the vanishing of these four coefficients
leaves a nonzero \(w\in\mathcal W\) for which both entries of
\(w_1\) have degree at most six. Thus
\[
      \eta(Z)=w_1(Z^5)(1,Z)^{\mathsf t}\ne0,\qquad
      \deg\eta\le31,\qquad \deg_V w^*\le31 .
\]
If \(w_0,w_1\) were dependent over \(K(V)\), the determinant of
\(w^*,w_1\) would vanish identically. At every mark with \(\eta(z)\ne0\),
equation~\eqref{cubic:marks} would then force \(w^*(V_z)=0\).
This gives at least \(65-31=34\) distinct zeros of \(w^*\), a
contradiction.

Now \(w_0,w_1\) are independent. Comparing the coefficients of
\(1,Y,Y^2\) in \(\det(w,w')=0\) shows that
\((w'_0,w'_1)\) is a scalar multiple of \((w_0,w_1)\) over \(K(V)\)
for every \(w'\in\mathcal W\). Indeed the constant and quadratic
terms give separate multipliers, and the linear term equates them.
Replace \(V^{a+5b}\) by \(V^aT^b\) in these four coordinates. All
minors on two rows and two columns of the new array still vanish,
since their \(V\)-degree is at most four and they vanish after
\(T=V^5\).

Divide a nonzero four-coordinate row by the gcd of its entries.
The resulting vector \(h\) generates all rows up to polynomial
multipliers \(c_{w'}\in K[V,T]\), since a reduced denominator
would have to divide every entry of \(h\). Let \(i,j\) be the
maximum degrees of the entries of \(h\) in \(V,T\), respectively.
The multipliers form an \(n\)-dimensional space with degree bounds
\((2-i,2-j)\). Hence
\[
                    5\le n\le (3-i)(3-j),\qquad i+j\le1 .
\]
Pair \(h\) with \((1,Z,Y,ZY)^{\mathsf t}\) to obtain a nonzero
polynomial \(L\). At each mark every product \(c_{w'}L\) vanishes.
After \(T=V^5\), the space of multipliers still has dimension \(n\),
as their \(V\)-degree before substitution is at most two.

If \(j=0\), the specialized multipliers have degree at most \(12\).
Their space contains a nonzero polynomial of degree at most
\(12-(n-1)\le8\), by cancelling the highest \(n-1\) coefficients.
Thus \(L\) has at least \(57\) marked zeros. Setting \(V=Z^5\)
in \(L\) gives a nonzero polynomial in \(Z,Y\) of bidegree at
most \((6,1)\), since \(i\le1\) and the two \(Z\)-powers before
substitution are \(0,1\). This violates Lemma~\ref{cubic:graphs}.
If \(j=1\), then \(i=0\) and the specialized multipliers have
degree at most seven. One has degree at most three and is nonzero,
so \(L\) has at least \(62\) marked zeros. Setting \(Y=T^5\)
in \(L\) gives a nonzero polynomial of bidegree at most \((6,1)\)
in \(T,Z\), again impossible by Lemma~\ref{cubic:graphs}.
\end{proof}

\begin{lemma}\label{cubic:short}
If \(n\ge5\), then \(2n\le15\), and there is a nonzero polynomial
in \(Z,T\) of bidegree at most \((30-2n,2)\) vanishing at all marks.
\end{lemma}

\begin{proof}
View a pair \(w=w_0+Yw_1\) as the four entries of \((w_0,w_1)\)
over \(K[V]\). We first show that the module generated by
\(\mathcal W\) has rank two in these four coordinates. Put
\[
     \Pi(V)=\prod_{z\in S}(V-V_z),\qquad
     \Delta(u,v)=\frac{\det(u^*,v^*)}{\Pi(V)} .
\]
By~\eqref{cubic:marks}, every \(\Delta(u,v)\) is a polynomial of
degree at most \(2\cdot37-65=9\). Choose \(u,v\) with
\(\Delta(u,v)\ne0\) by Lemma~\ref{cubic:two}. For every
\(w\in\mathcal W\) we have
\[
             \Delta(u,v)w=\Delta(w,v)u+\Delta(u,w)v .
\]
Indeed this holds after \(Y=V^{25}\) by the determinant identity
for three two-coordinate vectors. Each side has \(V\)-degree at
most \(9+12<25\) before substitution, so the identity holds with
\(Y\) independent. This proves the rank assertion.

The sum \(\mathcal W+V^2\mathcal W\) is direct. If
\(w,V^2w\in\mathcal W\), every exponent \(k\) occurring in \(w\)
has \(k,k+2\in\mathcal D\), hence \(5\mid k\). Thus \(w\) is a
pair of polynomials in \(V^5,Y\) of degrees at most \(2,1\).
Replace \(V^5\) by \(T\) and \(Y\) by \(T^5\), and pair with
\((1,Z)^{\mathsf t}\). The result vanishes on the marks and has
bidegree at most \((7,1)\) in \(T,Z\). Lemma~\ref{cubic:graphs}
makes it zero, which forces \(w=0\) since the two blocks of
\(T\)-powers are disjoint.

Let \(b_1,b_2\) be a reduced \(K[V]\)-basis of the module.
Its degrees \(s_1,s_2\) are at most \(12\) by the bound on the
generators. The part of the module through degree \(14\) contains
the direct sum just exhibited. By Lemma~\ref{lem:rows},
\[
                    2n\le 30-s_1-s_2 .
\]
Regard \(b_1,b_2\) once more as two-coordinate rows linear in \(Y\).
Their determinant \(P(V,Y)\) has bidegree at most \((s_1+s_2,2)\).
It remains nonzero after \(Y=V^{25}\), since the specialized
rows generate \(u^*,v^*\). All polynomial multiples and sums
preserve~\eqref{cubic:marks}, so
\[
          65\le\deg P(V,V^{25})\le s_1+s_2+50\le80-2n .
\]
Finally take fifth roots of the coefficients of \(P\) and rename
the variables \(Z,T\). The resulting polynomial evaluated at
\((z,T_z)\) has fifth power \(P(V_z,y_z)=0\), as required.
\end{proof}

\subsection{Restrictions on the final pencil}

Lemma~\ref{cubic:short} gives \(n\le7\), so~\eqref{cubic:first}
gives \(\rho\ge10\). Consequently
\begin{equation}\label{cubic:height}
           H\le9\quad(r=3),\qquad H\le23\quad(r=4).
\end{equation}
Moreover, if \(r=4\) and \(H\ge22\), then
\[
       n\ge27-2\rho\ge 2H-39\ge5,\qquad
       30-2n\le108-4H\le64-2H .
\]
In this case we therefore have a nonzero relation of bidegree
at most \((64-2H,2)\) in \(Z,T\).

Set \(P=B-YA\), and let \(G\) be the gcd of its maximal minors,
with bidegree \((u_0,v_0)\). At a mark,
\(P(z,y_z)\nu(T_z)=0\). By Lemma~\ref{higher:pencil},
\(G\ne0\), \(u_0\le H\) and \(v_0\le3\). For \(r=3\) we take
\(G=\det P\), which vanishes at every mark.

Suppose \(r=4\). Let \(\lambda\) be the row of signed maximal
minors divided by \(G\), and put \(\ell=\deg_Y\lambda\). By
Lemma~\ref{higher:pencil},
\[
   1\le\ell\le3-v_0,\qquad
   \lambda A=\sum_{j=0}^{\ell-1}Y^j c_j(Z),
   \qquad \deg_Z c_j\le H-u_0 ,
\]
where the \(c_j\) are independent over \(K(Z)\) and satisfy
\(c_j(z)\nu(T_z)=0\) at all marks.
For the set \(\mathcal E=\{z\in S:G(z,y_z)\ne0\}\) we also have
\begin{equation}\label{cubic:outside}
  |\mathcal E|\le\ell(H-u_0),\qquad
  (\lambda A)(z,y_z)=0\quad(z\in\mathcal E).
\end{equation}

In fact \(\ell\le2\). Otherwise the nonzero determinant with rows
\(c_0,c_1,c_2\) vanishes at all \(65\) marks, so \(3H\ge65\)
and \(H\ge22\). Take the relation of bidegree at most
\((64-2H,2)\) obtained above. Its coefficient row in \(1,T,T^2\)
can replace one of the three \(c_j\) while preserving independence
over \(K(Z)\). The new determinant still vanishes at all \(65\)
marks but has degree at most \(64-2H+2H=64\), a contradiction.

\subsection{Counting the marks}

\begin{proof}[Proof of Proposition~\ref{cubic:exclusion}]
Let \(F\) be an irreducible
mixed factor of \(G\) of bidegree \((u,v)\) in \(Z,Y\). If
\(F_Z=0\), Lemma~\ref{higher:inseparable} bounds its marks by
\(u+13v\), since \(Q=25\) and \(v\le3\).

For \(F_Z\ne0\), let \(h\) be a right kernel vector of \(P\)
modulo \(F\), nonzero modulo \(F\), with entries of bidegree at
most \((H',2)\). By Lemma~\ref{higher:kernel}, the coefficient row
of \((T-T_z)^2\) annihilates \(h(x,y_z)\) whenever \(F(x,y_z)=0\)
and \(x\ne z\). The bound~\eqref{higher:kernel-bound} becomes
\begin{equation}\label{cubic:fibre}
                  (53-3v)u\le 65\delta+5H'v ,
\end{equation}
with \(\delta=1\), or with \(\delta=0\) if the same pairing vanishes
also at \(x=z\).

\smallskip
\noindent\emph{Three rows.}
For a factor occurring once in \(G=\det P\), some column \(h\)
of \(\operatorname{adj}P\) is nonzero modulo \(F\). Otherwise
\(F^3\) divides \(\det(\operatorname{adj}P)=G^2\). This column
is a kernel vector modulo \(F\) and has bidegree at most \((8,2)\)
since a cofactor omits a row of positive degree in~\eqref{cubic:height}.
At a mark the adjugate is zero if the
rank is below two. In rank two every column is a multiple of
\(\nu(T_z)\), which the coefficient row of \((T-T_z)^2\)
annihilates. Thus for \(F_Z\ne0\),~\eqref{cubic:fibre} gives
\((53-3v)u\le40v\). As \(v\le3\), we have \(u<v\), and the
swapped conjugate bounds the number of marks by
\(u^2+v^2\le u+13v\).

A repeated mixed factor has \(v=1\), \(u\le4\). It contains at
most \(20\) marks, by the fractional linear bound for \(u=1\)
and by \(u^2+1\le17\) otherwise. This is within the allowance
\(2(u+13v)\) for two copies. Each coordinate fiber contains
at most one mark. Summing over factors with multiplicity gives
\(65\le u_0+13v_0\le9+39\), which is impossible.

\smallskip
\noindent\emph{Four rows.}
Here \(v_0\le3-\ell\le2\). For \(F_Z\ne0\),
Lemma~\ref{higher:pencil} supplies a kernel vector with
\(H'\le23\). Using \(\delta=1\) in~\eqref{cubic:fibre} gives
\[
           u\le 3\quad(v=1),\qquad u\le6\quad(v=2).
\]
For \(u\ne v\) we obtain \(u^2+v^2\le u+19v\), and for \(u=v=1\)
the bound \(20\) gives the same conclusion. Thus, unless \(G\)
has a factor of bidegree \((2,2)\), every factor, including
coordinate fibers, contains at most \(u+19v\) marks. Together
with~\eqref{cubic:outside} this gives
\[
          65\le\ell(23-u_0)+u_0+19(3-\ell).
\]
For \(\ell=1\) the right side is \(61\). For \(\ell=2\) it is
\(65-u_0\), forcing \(u_0=0\). Then \(G\) depends only on \(Y\)
and has degree at most one, so it contains at most one mark and
there are at most \(46\) outside it.

It remains to exclude a factor \(F\) of bidegree \((2,2)\).
Then \(\ell=1\), \(G=F C(Z)\) with \(\deg C=u_0-2\), and
\(\lambda A=c_0\). By~\eqref{cubic:outside}, all three entries
of \(c_0\) vanish at every \(z\in\mathcal E\). Put
\[
     t=|\mathcal E|+\deg C,\qquad
     (f_0,f_1,f_2)=\frac{c_0}{\prod_{z\in\mathcal E}(Z-z)} .
\]
This is a nonzero polynomial row of degree at most
\(23-u_0-|\mathcal E|=21-t\). At least \(65-t\) marks are on
\(G=0\) and off \(C=0\). All these marks lie on \(F\), so
Lemma~\ref{lem:contact} gives \(65-t\le48\), hence \(t\ge17\).
At the same marks \(\sum_{j=0}^2 f_j(z)T_z^j=0\). Taking fifth
powers shows that they also lie on
\[
                    J(Z,Y)=\sum_{j=0}^2 f_j(Z)^5 Y^j=0 .
\]
We have \(J\ne0\), \(J_Z=0\) and \(F_Z\ne0\) since \(\deg_Z F=2\).
If \(F\mid J\), differentiation in \(Z\) would give \(F^2\mid J\),
contrary to \(\deg_Y J\le2\). Lemma~\ref{lem:bezout} now yields
\[
                  65-t\le 10(21-t)+4 ,
\]
which requires \(9t\le149\) and contradicts \(t\ge17\).
\end{proof}

\section{Conclusion of the proof}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
A clique has size at most \(q\). Suppose a maximal one has size
strictly between \(m_q\) and \(q\). For \(e=1\), Proposition~\ref{spectral:range}
leaves only primes \(p\equiv1\pmod4\) with \(p\ge100000\).
Proposition~\ref{large:prime} then contradicts Lemma~\ref{lem:line}.
For \(e\ge2\) and \(q<81\), the only possibilities are \(9,25,27,49\),
covered by Propositions~\ref{spectral:range} and~\ref{prop:small}.
For \(q\ge81\) and \(e\ge2\), Lemma~\ref{lem:marks} gives a signed set.
Proposition~\ref{square:exclusion} excludes it for \(e=2\), when
\(p\ge11\). For \(e\ge3\), Proposition~\ref{prop:higher} excludes it
unless \(q=125\), and Proposition~\ref{cubic:exclusion} excludes that
last case.
\end{proof}

\clearpage
\hypertarget{formal-index}{}\section*{Index of formal proofs}
\pdfbookmark[1]{Index of formal proofs}{formal}
Each proof link fixes a revision and line number. The first gives the proof of the
\href{https://www.goldbach.tech/problems/arxiv-problems/?lemma=L-arxiv-problems-paley-clique-gap}{Goldbach problem},
excluding \((m_q,q)\)
in the formulation of Chen, Goryainov and Hu.\refn{11} The next three links
give the size bound, Theorem~\ref{thm:gap} and Corollary~\ref{cor:completion}. The
\href{https://github.com/CARL-JOSEPH-LEE/paley-clique-gap}{companion repository}
includes the sources, a pinned Lean~4 environment and an axiom audit.

The remaining rows match arguments. Lean uses elimination for intersections,
proves the character sum bound algebraically and checks finite certificates
in the kernel. In Section~\ref{sec:cubic}, Lean uses minors where the text
reduces a two-column module. The historical results quoted in the introduction are not
dependencies of the gap theorem.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rll@{}}
\toprule
Sec. & Argument & Lean declarations \\
\midrule1 & Clique gap and completion & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap.lean\#L25}{Gap}\enspace \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-gap/blob/9896af680bc53d20ff12f9cdf838cbf241e61647/Completion.lean\#L143}{Bound}\enspace \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-gap/blob/9896af680bc53d20ff12f9cdf838cbf241e61647/Completion.lean\#L158}{Sizes}\enspace \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-gap/blob/9896af680bc53d20ff12f9cdf838cbf241e61647/Completion.lean\#L169}{Completion} \\
1 & Coordinates and intersections & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Marked.lean\#L250}{Reduction}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Intersections.lean\#L134}{Zeros}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Intersections.lean\#L95}{Orders} \\
2 & Interpolation weights and degree & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/05ee2af3cb8b74c370f586baff529b19959af6de/lean/Conjectures/ArxivProblems/PowerDifferenceRigidity.lean\#L122}{Weights}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/05ee2af3cb8b74c370f586baff529b19959af6de/lean/Conjectures/ArxivProblems/PowerDifferenceRigidity.lean\#L155}{Degree}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/05ee2af3cb8b74c370f586baff529b19959af6de/lean/Conjectures/ArxivProblems/PowerDifferenceRigidity.lean\#L245}{Rigidity} \\
2 & Spectral window & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Correspondence.lean\#L124}{Relation}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Charts.lean\#L243}{Affine}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Window.lean\#L291}{Bands}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Window.lean\#L332}{Gap} \\
2 & Surplus point and parameter 9 & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Correspondence.lean\#L443}{Primes}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Correspondence.lean\#L448}{Nine} \\
3 & Pair interpolation and poles & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Rows.lean\#L366}{Transfer}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Rows.lean\#L521}{Band}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Rows.lean\#L894}{Pole}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Rows.lean\#L944}{Count} \\
3 & Low bidegree and comparison & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Equality.lean\#L299}{Curve}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Norm.lean\#L1225}{Comparison}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Norm.lean\#L1160}{Classification} \\
3 & Majority and extension & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Density.lean\#L188}{Majority}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Equality.lean\#L67}{Line}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Equality.lean\#L181}{Extension}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Prime.lean\#L50}{Primes} \\
4 & Three finite checks & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Cyclic.lean\#L1125}{Search}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Small.lean\#L377}{25}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Small.lean\#L382}{27}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Small.lean\#L387}{49} \\
5 & Signed coordinates & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Marked.lean\#L393}{Chart}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Marked.lean\#L168}{Agreement}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Marked.lean\#L509}{Marks} \\
5 & Common neighbors & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Quartic.lean\#L419}{Hasse}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Quartic.lean\#L600}{Pairs}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Caps.lean\#L141}{Moment}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Caps.lean\#L173}{Cap} \\
6 & Orders of contact & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SignedCurve.lean\#L935}{Orders}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SignedCurve.lean\#L1413}{Curve}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SignedCurve.lean\#L1450}{Width}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicCosts.lean\#L267}{125}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SignedCurve.lean\#L1458}{343} \\
7 & Pairs and digit blocks & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/DigitPairs.lean\#L327}{Span}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/DigitPairs.lean\#L427}{Pairs}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/DigitPairs.lean\#L468}{Point}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/DigitPairs.lean\#L753}{Factors} \\
7 & Reduced bases and shifts & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/RowSpaces.lean\#L459}{Basis}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/RowSpaces.lean\#L435}{Degrees}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/RowSpaces.lean\#L608}{Growth} \\
8 & Carries and rank & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SquareRank.lean\#L768}{Carries}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SquareRank.lean\#L867}{Rank}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SquareGraphs.lean\#L589}{Degrees} \\
8 & Two quartics and the square case & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SquareGraphs.lean\#L1089}{Quartics}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SquarePower.lean\#L78}{Rows}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/EndSquare.lean\#L7}{Squares} \\
9 & Growth and specialization & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/DigitShifts.lean\#L1238}{Shifts}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Specialization.lean\#L484}{Specialization}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/EarlyRanks.lean\#L613}{Ranks} \\
9 & Early ranks and degree budget & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/EarlyRanks.lean\#L400}{Graph}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/EarlyRanks.lean\#L540}{81}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/EarlyRanks.lean\#L581}{343}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/EarlyRanks.lean\#L562}{625}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CompositePower.lean\#L113}{Degrees} \\
9 & Pencils and fibers & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/DigitShifts.lean\#L1325}{Rows}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Pencil.lean\#L340}{Square}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Pencil.lean\#L833}{Minors}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Kernels.lean\#L485}{Kernel} \\
9 & Degree costs and higher powers & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Kernels.lean\#L639}{Inseparability}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/ComponentRates.lean\#L270}{Costs}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CompositePower.lean\#L227}{Powers} \\
10 & Graph bounds & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicGraphs.lean\#L575}{First}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicGraphs.lean\#L567}{Second}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicGraphs.lean\#L636}{Degree-seven} \\
10 & Two columns & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicGraphs.lean\#L1320}{Rank}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicGraphs.lean\#L1645}{Columns}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicCosts.lean\#L714}{Relations} \\
10 & Final pencil at 125 & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicCosts.lean\#L286}{Square}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicCosts.lean\#L365}{Excess}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/CubicCosts.lean\#L124}{Exception}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Cube125.lean\#L403}{Conclusion} \\
11 & Assembly of the cases & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/EndCube.lean\#L7}{Cube}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Reduction.lean\#L28}{Higher}\enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Reduction.lean\#L64}{Assembly} \\
\bottomrule
\end{tabular}
\end{center}

\section*{Acknowledgments}
\pdfbookmark[1]{Acknowledgments}{ack}
I thank \href{https://www.goldbach.tech/}{Our Goldbach Community}
for the problem archive and the infrastructure for checking and
sharing formal proofs. I am grateful to the contributors to
Formal Conjectures for recording the question, and to the Lean
and Mathlib communities for the tools used here.

\clearpage
\paragraph{Use of artificial intelligence.}
OpenAI models running in Codex played a primary role in developing
the mathematical arguments, writing the Lean proofs and preparing
the manuscript. Separate AI agents also checked the exposition
against the formalization and reviewed the literature. The Lean
kernel checks the formal statements. It does not certify historical
priority or the correspondence of every step of the text to code.

\section*{References}
\pdfbookmark[1]{References}{refs}
\begingroup
\small
\newcommand{\bibentry}[2]{\par\smallskip\noindent\hangindent=2.15em
\makebox[2.15em][l]{\hypertarget{ref#1}{[#1]}}#2\par}
\bibentry{1}{A. Blokhuis,
\href{https://doi.org/10.1016/1385-7258(84)90036-2}{On subsets of
\(\mathrm{GF}(q^2)\) with square differences},
\emph{Indag. Math. (Proc.)} \textbf{87} (1984), 369--372.}
\bibentry{2}{R. D. Baker, G. L. Ebert, J. Hemmeter and A. Woldar,
\href{https://doi.org/10.1016/S0378-3758(96)00006-7}{Maximal cliques in
the Paley graph of square order}, \emph{J. Statist. Plann. Inference}
\textbf{56} (1996), 33--38.}
\bibentry{3}{S. Goryainov, A. Masley and L. Shalaginov,
\href{https://doi.org/10.1016/j.disc.2022.112853}{On a correspondence
between maximal cliques in Paley graphs of square order},
\emph{Discrete Math.} \textbf{345} (2022), 112853.
\href{https://arxiv.org/pdf/2102.03822v3\#page=2}{Problem~3, preprint p.~2}.}
\bibentry{4}{J. W. P. Hirschfeld and T. Sz\H onyi,
\href{https://doi.org/10.1016/S0195-6698(13)80101-1}{Constructions
of large arcs and blocking sets in finite planes},
\emph{European J. Combin.} \textbf{12} (1991), 499--511.}
\bibentry{5}{S. Goryainov, V. V. Kabanov, L. Shalaginov and
A. Valyuzhenich, \href{https://doi.org/10.1016/j.ffa.2018.05.001}{On
eigenfunctions and maximal cliques of Paley graphs of square order},
\emph{Finite Fields Appl.} \textbf{52} (2018), 361--369.}
\bibentry{6}{M. Kiermaier and S. Kurz,
\href{https://arxiv.org/abs/0804.1285}{Maximal integral point sets in
affine planes over finite fields}, \emph{Discrete Math.} \textbf{309}
(2009), 4564--4575.}
\bibentry{7}{C. H. Yip,
\href{https://doi.org/10.4153/S0008439523000607}{Erd\H os--Ko--Rado
theorem in Peisert-type graphs}, \emph{Canad. Math. Bull.} \textbf{67}
(2024), 176--187.}
\bibentry{8}{G. Martin and C. H. Yip,
\href{https://doi.org/10.1090/proc/17035}{Distribution of power residues
over shifted subfields and maximal cliques in generalized Paley graphs},
\emph{Proc. Amer. Math. Soc.} \textbf{153} (2025), 109--124.}
\bibentry{9}{T. Sz\H onyi, \href{https://doi.org/10.1007/BF01204725}{Note
on the existence of large minimal blocking sets in Galois planes},
\emph{Combinatorica} \textbf{12} (1992), 227--235.}
\bibentry{10}{A. E. Brouwer,
\href{https://aeb.win.tue.nl/preprints/paleyclique-v2.pdf}{Maximal cliques
in the Paley graph of square order}, note dated 22 September 2022.}
\bibentry{11}{H. Chen, S. Goryainov and C. Hu,
\href{https://arxiv.org/abs/2410.04024}{Second largest maximal cliques
in small Paley graphs of square order}, arXiv:2410.04024 (2024).}
\bibentry{12}{C. Hu and H. Chen,
\href{https://gxkz.cbpt.cnki.net/portal/journal/portal/client/paper/54a070851e2d661672a8ac562f59288f}{Second-largest
maximal cliques in Paley graphs of square order} (in Chinese),
\emph{J. Guangxi Univ. (Nat. Sci. Ed.)} \textbf{51} (2026), 476--487.
\href{https://doi.org/10.13624/j.cnki.issn.1001-7445.2026.0476}{DOI}.}
\bibentry{13}{A. E. Brouwer, S. Goryainov, L. Shalaginov and C. H. Yip,
\href{https://doi.org/10.1007/s10623-026-01850-w}{Cliques in Paley
graphs of square order and in Peisert graphs}, \emph{Des. Codes Cryptogr.}
\textbf{94} (2026), article 101.
\href{https://arxiv.org/pdf/2503.09914\#page=3}{Preprint, Section~1.6}.}
\bibentry{14}{A. Cochrane, \href{https://arxiv.org/abs/2612.36673}{Breaking
the square-root barrier for Paley cliques and bilinear character sums},
arXiv:2612.36673 (2026), Sections~3--4.}
\bibentry{15}{J. H. Silverman,
\href{https://doi.org/10.1007/978-0-387-09494-6}{\emph{The Arithmetic
of Elliptic Curves}}, second edition, Graduate Texts in Mathematics
\textbf{106}, Springer, 2009, Theorem~V.1.1.}
\endgroup
\end{document}